\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage[textwidth=157mm,textheight=238mm,top=29mm,
            headheight=14pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm}

\usepackage{newpxtext,newpxmath}
\usepackage{microtype}
\usepackage{enumitem,booktabs,caption,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{titlesec}
\definecolor{ink}{HTML}{153F54}
\definecolor{sea}{HTML}{00695F}
\definecolor{rust}{HTML}{A33A27}
\definecolor{slate}{HTML}{485761}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
            pdfdisplaydoctitle=true,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={All-Target Integer 3SUM on the Word RAM with Counts, Signed Sums and Witnesses},
  pdfauthor={AI-generated research manuscript},
  pdfsubject={AI research candidate. A deterministic program with simultaneous time and space bounds.},
  pdfkeywords={Integer 3SUM, Word RAM, All-Nums-3SUM, All-Integers-3SUM, exact counting, witnesses, signed weights, asymptotic rank}}
\ifdefined\pdfinfoomitdate \pdfinfoomitdate=1 \fi
\ifdefined\pdftrailerid \pdftrailerid{} \fi
\ifdefined\pdfsuppressptexinfo \pdfsuppressptexinfo=15 \fi
\input{glyphtounicode}
\renewcommand{\subsectionmark}[1]{}
\titleformat{\section}{\large\bfseries}{\thesection}{.75em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt minus 2pt}{5pt}
\titlespacing*{\subsection}{0pt}{10pt plus 2pt minus 1pt}{3pt}
\setlist{leftmargin=1.75em,itemsep=3pt,topsep=4pt,parsep=0pt}
\newtheorem*{wordresult}{Theorem W1}
\newtheorem{lemma}{Lemma}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexid}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textsc{doi}:\nolinkurl{#1}}}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Ftwo}{\mathbb F_2}

\newcommand{\ind}{\mathbf 1}
\newcommand{\vx}{\mathbf{x}}
\newcommand{\vy}{\mathbf{y}}
\newcommand{\vz}{\mathbf{z}}
\newcommand{\res}{\mathbf{w}}
\newcommand{\Hh}{\mathcal H}
\newcommand{\Ss}{\mathcal S}
\newcommand{\Ff}{\mathcal F}
\newcommand{\Dd}{\mathcal D}
\newcommand{\Yy}{\mathcal Y}
\newcommand{\Sa}{\mathsf A}
\newcommand{\Sb}{\mathsf B}
\newcommand{\Sc}{\mathsf C}
\newcommand{\Sp}{\mathsf P}
\newcommand{\wt}{\mathrm{wt}}
\newcommand{\poly}{\mathrm{poly}}

\newcommand{\E}{\mathbb E}

\newcommand{\cross}{\mathcal J}
\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\code}[1]{\texttt{\detokenize{#1}}}

\begin{document}

\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries All-Target Integer 3SUM on the Word RAM\\[3pt]
with Counts, Signed Sums and Witnesses\par}
\vspace{10pt}
{\large AI-generated research manuscript\par}
\vspace{3pt}
{\small AI research candidate \enspace$\cdot$\enspace Version 1
 \enspace$\cdot$\enspace 21 December 2026\par}
\end{center}

\begin{abstract}
On a Word RAM with \(O(\log(n+2))\)-bit words, we give a deterministic
algorithm for all-target integer 3SUM. For each position of the target
list it returns the number of matching index pairs, the sum of their
signed weight products and a witness whenever the count is positive.
One execution takes \(O(n^{1.8357})\) time and uses \(O(n^{1.663})\)
writable words in the worst case. The lists have length at most \(n\)
and polynomially bounded integer entries and weights. No Real RAM
operations are assumed. The algorithm controls the number of distinct
digit residuals in a projected cell even when the cell contains many
pairs. A test using unit weights then recovers two exact sums through
cancellation. We give a Lean proof for a fixed instruction tree per
input class, including the cost of selecting the projections.
\end{abstract}

\section{Result and scope}\label{sec:result}
Let \(A,B,C\) be lists of integers of lengths \(n_A,n_B,n_C\le n\),
respectively. We attach signed integer weights \(f_i\) to \(A_i\) and
\(g_j\) to \(B_j\). At target position \(k\) the prescribed set is
\[
  I_k=\{(i,j): 0\le i<n_A,\ 0\le j<n_B,\ A_i+B_j=C_k\}.
\]
The two roles in a pair are ordered. Occurrences of the same value at
different positions remain distinct. The lists may overlap, and any of
them may be empty.

\begin{wordresult}\label{thm:W1}
Fix integers \(\kappa\ge1\) and \(h\ge0\). Suppose that list entries
have absolute value at most \(n^\kappa\) and weights have absolute value
at most \((n+2)^h\). There is a deterministic Word RAM program, with
word length \(O_{\kappa,h}(\log(n+2))\), that writes, for every \(k\),
\begin{equation}\label{eq:answer}
       \bigg(\abs{I_k},\quad\sum_{(i,j)\in I_k} f_i g_j,\quad u_k,\quad v_k\bigg).
\end{equation}
If \(I_k=\varnothing\) then \(u_k=v_k=0\). Otherwise
\((u_k-1,v_k-1)\in I_k\). The same execution takes worst-case time
\(O_{\kappa,h}(n^{1.8357})\) and at most
\(O_{\kappa,h}(n^{1.663})\) writable words, including the answers.
\end{wordresult}

The program and the constants are fixed before \(n\) and the instance.
For \(n\ge2\), any fixed polynomial magnitude bounds are
dominated by suitable powers of \(n\). At \(n=1\) we use the displayed
bounds. At \(n=0\) the three lists are empty.
The resource estimates are asymptotic. The fixed tables and the
threshold for using them are far beyond practical sizes.

\step{What can cancel}
Take \(A=(2,2,-1)\), \(B=(3,6)\), \(C=(5,4,5)\),
\(f=(1,-1,0)\) and \(g=(7,2)\). Each occurrence of 5 has three matches
and signed sum zero. Each still needs a pair of indices. The two zero
sums at targets 5 and 4 have different meanings. Our test for support
uses a third channel whose weights are all one.

The challenge is to share the work of many such requests without storing all the matching pairs.
Sections~\ref{sec:merge} and~\ref{sec:probe} give the two operations
that make this possible.

\newpage
\subsection{Relation to earlier results}\label{sec:related}
On distinct values the Boolean part of~\eqref{eq:answer} is
\emph{All-Nums-3SUM}, also called All-Numbers 3SUM, in the three-set
form of Chan, Vassilevska Williams and Xu~\cite[Problems 2.1--2.2]{cvx}.
Negate the target set to use the zero-sum convention. Permuting the roles
gives the reporting form All-Integers-3SUM of Vassilevska Williams and
Williams~\cite[Section 8]{ww}. The set-counting variant is
\(\#\)All-Nums-3SUM~\cite[Problem 2.8 and the convention following Problem 2.10]{cvxcount}. Equivalences under
truly subquadratic reductions need care here. For example,
\cite[Theorem 8.10]{cvxcount} gives a randomized conversion with
some positive exponent saving. A qualitative equivalence, including
the deterministic equivalence of global counting and decision in
Fischer, Jin and Xu~\cite[Theorem 1.3]{fjx},
does not specify the joint cost in Theorem W1.

\step{Integer results}
Alman and Vassilevska Williams~\cite[Theorems 2 and 22]{avw} use
selected entries of matrix products in their deterministic integer
3SUM algorithm. Chan, Itakura, Ma and Yu~\cite[Corollary 2.4]{cimy}
explicitly compute the target membership vector by a randomized
algorithm, with balanced exponent \(1.965\). Carmel~\cite[Theorem 1.1
and Section 5]{carmel} gives a randomized \(O(n^{1.921})\) decision
bound, with target reporting in the proof. In a public working note,
shreshth-s~\cite[Corollary 65]{thin} gives a deterministic
\(O(n^{1.9931055})\) algorithm for exact counts at every target of
three integer sets. Thus even exact per-target counts have precedent.

The Word RAM benchmark proofs of He~\cite{he}, Spinoti~\cite{spinoti}
and {\O}stergaard~\cite{ostergaard} achieve exponents near \(1.81899\)
for deciding whether three different positions in one list sum to zero.
Their common end statement~\cite{endstatement} asks for one verdict.
He uses a compressed tensor construction and recovers counts internally,
as seen in the identity \code{Boost.Shell.recover}. The final lift takes
an existential test over colours and carries. The benchmark does not
require~\eqref{eq:answer} or a separate working-space exponent.
Its smaller running-time exponent is important context. We make
no claim of a time record or a lower bound on possible adaptations.

\step{Liu's algorithms}
Liu~\cite[Theorem 1.1]{liu} gives a deterministic
\(O(n^{1.8340})\) algorithm on reals for a global 3SUM decision and
one witness on positive instances. The minimizing indices returned
at all positions in the other part of that theorem concern min-plus
convolution. Appendix A bounds the number of input occurrences in
each physical real register, before cancellation, by a polynomial,
including both halves of a signed representation. On polynomial-size
integer inputs, a mass bound \(n^b\) gives magnitude at most
\(n^{\kappa+b}\). Consequently the stated invariant allows the
algorithm's real operations to be simulated on a short-word Word RAM
at the same time exponent. This argument depends on the invariant.

There is also a reason to look beyond the printed output. Liu's
Lemmas 2.2 and 3.1 provide capped listing and recovery operations.
The proof of Proposition 4.2 in Liu~\cite{lm} lists false
passes and sorts by the three indices to remove duplicates.
This suggests spending a listing budget on failures of the digit
equations alone. One could also assign a false pass to its first
failed equation, so that overlapping tests subtract it only once.
In such an approach the listing budget would not have to cover
the genuine matches. These
ingredients make all-target extensions plausible even at the smaller
time exponent. We do not attribute a joint time and workspace theorem
to either source. Our proof uses the site permutations, shared weight
coordinates, fourth tensor site and displacement correction from
\cite[Section 6 and Appendix C]{liu}, and the variance method of
\cite[Appendix B]{lm}. We give the specific constructions and charges
needed here.

\step{Earlier deterministic filtering}
The use of a finite list of hash rows, weighted tests and collision
cleanup in our construction builds on the framework described by
Wang~\cite[Sections 4--5]{wang}. Wang credits the ternary construction
and refinements of c0ldzy17, Wharton and Bojnal~\cite{ternary},
as well as Jain's deterministic filtering~\cite{jain}.
We retain the row selection problem and replace the underlying
weighted computation. The weights in~\eqref{eq:answer} are arbitrary
input data, separate from costs assigned to cache entries.

\step{Contribution}
We combine deterministic row tests with a bound on the
\emph{support} of the residuals in each cell. This permits arbitrarily
large cell multiplicities. We price the tests before expanding their
correction lists, and reuse one workspace for the signed monomials
that determine the answers. The proof gives all four words per
target and both bounds on one execution. We separate the proof of
a fixed rational tensor formula from its implementation on short
words. No transfer of a general Real RAM algorithm is used.

\section{Program and proof strategy}\label{sec:model}

\subsection{Word operations}
The read-only input consists of \(n,n_A,n_B,n_C\), followed by
\(A,f,B,g,C\), each padded with zeros to length \(n\). The program
can copy words, load a literal, read the input, read and write working
memory by indirect address, and apply addition, subtraction,
multiplication, Euclidean quotient and remainder, less-than and equality.
The two division operations give zero on a zero divisor. Control uses
zero tests, sequencing and loops. All addresses must be nonnegative and
in range. A fixed \(d_w\) bounds the magnitudes of words, literals,
program size and address space by \((n+2)^{d_w}\). Arithmetic is exact
within this bound. This requires at most
\(2+d_w(1+\lfloor\log_2(n+2)\rfloor)\) bits including a sign bit.
The program has no instruction for inspecting its time or space bound.

The cost model assigns 16 units to an atomic instruction, one to a
skip or a sequencing node, three to a test or loop exit and four in
addition to body and continuation on a loop iteration. These fixed
charges permit a direct implementation by short-word instructions.
In particular the bounded multiplication need only return a result that
fits the chosen word. The \(s_w\) writable words start at zero. The final
store contains~\eqref{eq:answer} at offsets \(4k,\ldots,4k+3\).
If \(t\) is the execution cost, we charge in total
\begin{equation}\label{eq:total}
 T=t+16\big((4+5n)+s_w+4n+1\big).
\end{equation}
The additional terms budget for supplying the padded input, clearing
memory and reading back the output. They are external charges in the
formal model. An answer word already equal to zero may remain untouched.
Space is the size of a sufficient contiguous working area. Charging the
read-only tape as well adds \(O(n+1)\) words.

\subsection{How the program spends its time}
Group each list by value and keep a representative original index.
For a source value \(a\), write \(m_A(a)\) for its multiplicity and
\(F(a)=\sum_{i:A_i=a}f_i\). Use \(m_B\) and \(G\) on the other side.
The two output channels at a target value \(c\) use
\begin{equation}\label{eq:channels}
   \big(m_A(a)m_B(b),\,F(a)G(b)\big)
   \qquad(a+b=c).
\end{equation}
This follows by summing over the Cartesian product of two sets of
positions. The answers are copied to each occurrence of \(c\).
There is no target multiplicity factor.

For each possible pattern of digit carries, we embed the three lists
in one vector space. A pair at a target is a match for that pattern
exactly when its residual vector is zero. A linear projection leaves
many false matches. The following three steps allow the program to
keep them implicitly.

\begin{enumerate}
\item Choose the projection one row at a time. A cell is specified by
a target and a prefix of the left label. A rank test limits the number
of \emph{different} residuals in each final cell after removing label
collisions. The removed keys are handled separately.
\item To implement the test and evaluate the final cells, compute
many weighted cell sums at once. We merge prescribed entries of a
product, then subtract every foreign contribution. Before paying for
any long list of subtractions, count its potential entries by looking
up group lengths. Test a proposed row against this cost.
\item Within a cell, a bounded list of possible squared residual
lengths can be found from moments. One covering polynomial isolates
length zero in both channels of~\eqref{eq:channels}. The count tells
us where to look for a witness. Merge the results over carries.
\end{enumerate}

Figure~\ref{fig:scheme} shows why the same evaluation procedure is
used during projection design and after the projection has been fixed.
We first prove the reconstruction and row-selection arguments. The
rest of the proof constructs the weighted evaluator and bounds the
work of all calls, including failed trials.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,
 nodebox/.style={draw=ink,rounded corners=1.1mm,line width=.55pt,fill=ink!3,
   align=center,font=\small,minimum height=11mm,inner sep=1.4mm},
 edge/.style={-{Stealth[length=2.1mm]},draw=ink,line width=.72pt},
 use/.style={edge,densely dashed,draw=sea}]
\node[nodebox,text width=35mm] (test) at (21,32) {Trial row\\collision and cost tests};
\node[nodebox,text width=36mm] (rank) at (76,32) {Indicator sums\\test the cell ranks};
\node[nodebox,text width=35mm] (done) at (131,32) {Final labels\\mark colliding keys};
\node[nodebox,text width=35mm,draw=sea,fill=sea!4] (prod) at (21,5)
  {Weighted evaluator\\merge and correct};
\node[nodebox,text width=36mm] (mom) at (76,5) {Signed monomials\\recover both sums};
\node[nodebox,text width=35mm] (read) at (131,5)
  {Check removed keys\\and recover indices};
\draw[edge] (test)--(rank);
\draw[edge] (rank)--(done);
\draw[edge] (rank.north) -- ++(0,5) -| (test.north);
\node[fill=white,inner sep=.65mm,text=ink,font=\scriptsize] at (48.5,43) {retry or next row};
\draw[edge] (done.south) -- ++(0,-5) -| (mom.north);
\draw[edge] (mom)--(read);
\draw[use] (prod.east)--(mom.west);
\draw[use] (prod.north) -- ++(0,7) -| ([xshift=-9mm]rank.south);
\end{tikzpicture}
\caption{One carry. Solid arrows show the main computation. Dashed
arrows show two uses of the same evaluator. The early cost test can
reject a row before the evaluator expands its correction lists.}
\label{fig:scheme}
\end{figure}

\subsection{The size grid}\label{sec:grid}
All logarithms in rates are binary. We give the integer scales here
to distinguish the exact bound from a calculation with ideal exponents.
Write
\[
   P_0=16\,000\,000,\qquad \rho=P_0-1,\qquad r=3\rho,\qquad
   b_0=2^{P_0(\kappa+2)}.
\]
Fix a prime \(p>\!4b_0\). Choose a sufficiently large integer \(m\)
depending on \(p\). One block has nominal size \(M=P_0m\) bits.
A fixed tensor power \(k_0\ge1\) is chosen after that block.
With \(u=2^{mk_0}\), take the least \(v_0\ge0\) for which
\((u^\rho)^{v_0}\ge n\). Define
\[
   a_0=k_0v_0,\qquad z=2^{ma_0}=u^{v_0},\qquad
   X=z^{P_0}=2^{Ma_0}.
\]
For all sufficiently large \(n\),
\begin{equation}\label{eq:scale}
  z^{\rho-1}\le n\le z^\rho\le u^\rho n .
\end{equation}
Indeed the last inequality follows by minimality, and \(z\ge u^\rho\)
eventually. Integer arithmetic and comparisons suffice to compute \(v_0\).
A separate fixed branch handles smaller \(n\).

A segment of rate \(t/P_0\) uses
\(\lceil\log_p(2^{tm})\rceil\) field coordinates per block, and hence
has between \(z^t\) and \(z^{t+1}\) possible values over the
\(a_0\) blocks, since \(p\le2^m\). Table~\ref{tab:grid} specifies the
six segments of a full label. They are outputs of a common linear
map on the digit vectors. Their rates need not sum to one.
\begin{table}[htbp]
\centering\small
\caption{Label segment sizes by selection phase. The rates are exact rationals.
Each row is rounded separately.}\label{tab:grid}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}llrr@{}}
\toprule
Part & Segment & \(t\) & Rate \(t/P_0\)\\
\midrule
High & Direct axis \(\Ss\) & \(2\,763\,200\)& \(L=.1727\)\\
High & Shared header of \(\Ff\) & \(6\,064\,000\)& \(\lambda=.379\)\\
High & Rest of \(\Ff\)& \(1\,777\,600\)& \(.1111\)\\
Middle & Tag of \(\Dd\)& \(983\,200\)& \(s=.06145\)\\
Middle & Rest of \(\Dd\)& \(3\,580\,000\)& \(.22375\)\\
Tail & \(\Yy\)& \(6\,227\,200\)& \(y_*=.3892\)\\
\bottomrule
\end{tabular*}
\end{table}

The high space \(\Hh=\Ss\oplus\Ff\) has rate
\(H=L+f_0=.6628\), with \(f_0=.4901\). The middle rate is
\(\delta=.2852\). Write \(\gamma=.3372\), so \(H=1-\gamma\)
and \(\delta+y_*=2\gamma\). Let
\[
  R=p^{d_H}=|\Hh|,\quad D=p^{d_D}=|\Dd|,\quad
  Y_*=p^{d_Y}=|\Yy|.
\]
In particular \(R^2DY_*\ge X^2\). This small amount of expansion
relative to \(n^2\) will force an integer rank score below one.
We use \(Y=p^v\) for a tail prefix of \(v\) rows.

\section{Residuals, counts and witnesses}\label{sec:residuals}

\subsection{A unique carry for each pair}
Put \(M_0=n^\kappa\) and \(d=\lfloor\log_{b_0}(4M_0)\rfloor\).
We work in the large-input branch. Use \(d+1\) digits for each of
\(a+M_0,b+M_0,c+2M_0\), where \(a,b,c\) are distinct-value keys
in their respective lists. Write the digit vectors as
\(\vx(a),\vy(b),\vz^0(c)\), least significant digit first. For a bit
pattern \(\tau=(\tau_1,\ldots,\tau_d)\) put \(\tau_0=\tau_{d+1}=0\)
and define, for \(0\le i\le d\),
\[
  \vz_i(c)=\vz^0_i(c)+b_0\tau_{i+1}-\tau_i,\qquad
  w_i=\vx_i(a)+\vy_i(b)-\vz_i(c).
\]
Use these integers for scalar arithmetic and their reductions modulo
\(p\) for linear maps. Each list embeds injectively at fixed \(\tau\),
since the target adjustment is common to all targets. Each
\(\abs{w_i}\le 2b_0-1\), so the field vector \(\res\) determines
each signed integer \(w_i\).

There is exactly one pattern with \(\res=0\) for each true pair and
none for a false pair. In fact, the incoming bit and the two source
digits determine the outgoing bit by Euclidean division. The input
bound excludes overflow. Conversely the digit equations telescope
after multiplication by \(b_0^i\). Testing only the resulting integer
equality inside each carry would count a true pair repeatedly.
Changing one internal carry changes two adjacent residuals by
\(-b_0,+1\) or their negatives, preserving their radix-weighted sum.
The number of patterns satisfies
\[
  2^d\le z,\qquad
  P_0(\kappa+2)d\le 2+\kappa\log n\le(\kappa+2)\log n
\]
for \(n\ge2\), by~\eqref{eq:scale}.

\subsection{Cells and the sum interface}
Choose the linear forms on \(\Fp^{d+1}\) in three phases, first high,
then middle, then tail. Table~\ref{tab:grid} gives the sizes.
The implementation prepends each new high row to the high vector,
and prepends middle and then tail rows to the low vector.
Thus in the final low vector the tail precedes the middle part.
In the high vector the direct segment comes first. The remaining high
segments and the middle segments are arranged blockwise. We name the
components throughout by their roles, independently of storage order.
At any stage write \(L_H\) for the high rows
so far, \(L_0\) for all rows so far, and use the zero-dimensional
map when no rows have been chosen. A cell at \((c,e)\) consists of
the pairs of source keys satisfying
\[
        L_H\vx(a)=e,\qquad L_0\res=0 .
\]
Its size can be large. Our basic operation returns the array
\begin{equation}\label{eq:weighted}
     W_{c,e}(\alpha,\beta)
       =\sum_{\substack{L_H\vx(a)=e\\L_0\res=0}}\alpha(a)\beta(b)
\end{equation}
for bounded signed integer functions on source keys. It reads the same
projection on both sides. In particular a different pair of weights
does not cause the program to select a new projection. During
selection we use indicator functions. During decoding we set
the weights of removed keys to zero.

At full length, mark a source key for removal if a \emph{different}
key of that source has the same full label. Unmarked keys on either
side have injective full labels. Call the restriction to unmarked
keys the retained cell. Section~\ref{sec:rows} will guarantee that
each such cell has at most
\begin{equation}\label{eq:support}
                   K=2p^r
\end{equation}
distinct residual vectors. This is a constant, even though the
number of digit coordinates grows.

\subsection{Recovering two sums from unit-weight support}\label{sec:moments}
For a retained record \(i\) let
\[
  s_i=\sum_{\nu=0}^d w_\nu^2,\qquad
  0\le s_i\le B_0=(d+1)(2b_0-1)^2 .
\]
These are integer squares. The image of the residual set under this
map has size at most \(K\). Write \(m_i,f'_i\) for the two products
in~\eqref{eq:channels} of this record. Obtain the moments
\[
 U_j=\sum_i s_i^j\quad(0\le j\le2K),\qquad
 V_j=\sum_i m_i s_i^j,\quad Z_j=\sum_i f'_i s_i^j\quad(0\le j\le K).
\]
Zeroth powers are one, including at zero.

\begin{lemma}\label{lem:recover}
The three moment sequences determine, by a deterministic search
using \(\poly(\log(n+2))\) word operations per cell, the two sums
restricted to records with \(s_i=0\).
\end{lemma}
\begin{proof}
Enumerate all ordered \(K\)-tuples of integers from \([0,B_0]\).
For a tuple \(t\), put \(Q_t(X)=\prod_{\nu=1}^K(t_\nu-X)\).
The unit channel evaluates \(\sum_i Q_t(s_i)^2\) by linearity.
This nonnegative integer vanishes precisely when the tuple covers
every score. A passing tuple exists by~\eqref{eq:support}, with
repetitions and extra roots allowed. The empty cell causes no exception.

Delete every zero root, obtaining
\(P_t(X)=\prod_{\nu:t_\nu\ne0}(t_\nu-X)\). Its constant term
is a positive integer, also for an empty product. For either channel
\((v_j)_j=(\sum_i a_i s_i^j)_j\), a passing tuple gives
\begin{equation}\label{eq:readzero}
  \frac{\sum_j [X^j]P_t(X)\,v_j}{P_t(0)}
          =\sum_{i:s_i=0}a_i .
\end{equation}
Every nonzero score is killed and every zero score is multiplied by
the denominator. Division is exact, even if the numerator is negative.
The program applies a root \(t_\nu\) by replacing a shifted moment
\(v_j\) with \(t_\nu v_j-v_{j+1}\). It can overwrite the result on
every successful trial, since all successful outputs agree. There
are \((B_0+1)^K\) trials. The degree is fixed and all inputs to this
calculation have polynomial magnitude, so the same holds for the
intermediates.
\end{proof}

To obtain the moments, expand
\[
  (x+y-z')^2=x^2+y^2+(z')^2+2xy-2xz'-2yz'.
\]
Raising the sum over coordinates to power \(j\) gives an ordered
list of \((6(d+1))^j\) products. Each separates into a function of
\(a\), a function of \(b\) and a factor computed from the target
digits. Put the two source factors and the desired channel weights
into~\eqref{eq:weighted}, and multiply by the target factor on
readback. A constant number of moment orders therefore uses only
polylogarithmically many weighted calls. The moment bound is on
\emph{distinct} scores. Unit weights prevent cancellations from
hiding a score during the search.

\subsection{Restoring removed keys and positions}
For each original target position scan the removed left keys.
Look up the right complement in the original key dictionary and
test the full digit equation for this carry. Then scan the removed
right keys, requiring the left complement to be unmarked. Reject
a complement outside the allowed range before using it as a key.
Include both products of~\eqref{eq:channels} on success. The two
scans are disjoint, and together with retained cells partition all
true pairs for this pattern. The number of removed keys is at most
the number of ordered collisions between distinct keys on the
same side.

A positive retained count identifies at least one high cell containing
a true pair, since both multiplicities are positive. Choose the first
positive cell in a fixed order. For this single high label enumerate
the \(DY_*\) low labels of the left key. The full right label is
determined by subtraction from the target label. Consult the two
inverse dictionaries and test the actual digit equation. Full-label
injectivity on the retained keys guarantees that some test succeeds.
Look up original representatives of the two keys. The algorithm can
repeat this deterministic search for separate fields of the same
witness. It pays for these scans in each carry.

Finally add the two numerical answers over carries and keep a
successful pair if one exists. Uniqueness of the carry proves the
two identities in~\eqref{eq:answer}. The nonnegative count decides
existence. Targets with equal values can read the same representative
cell data, but each target position receives its own result.

\section{Choosing the projection}\label{sec:rows}

\subsection{A short list of candidate rows}
We need a deterministic multiset of linear forms on \(\Fp^{d+1}\).
For \(1\le j\le 2r\), any \(j\) independent vectors and any prescribed
\(j\) values must have joint frequency at most \(2p^{-j}\).
Take the least \(e_0\) for which \(p^{e_0}\ge p^{4r}(d+1)\), and put
\(E=\mathbb F_{p^{e_0}}\). Fix a nonzero \(\Fp\)-linear functional
\(\pi:E\to\Fp\). Enumerate the \(E^2\) choices of \((u,v)\), using
the row
\[
  L_{u,v}(x)=\pi\bigg(v\sum_{i=0}^d x_i u^i\bigg).
\]
For fixed independent vectors, a nontrivial linear combination gives
a nonzero polynomial of degree at most \(d\). The fraction of \(u\)
where the evaluations lose independence is at most
\(p^j(d+1)/|E|\le p^{-j}\). Otherwise the linear forms in \(v\)
are independent. Indeed multiplication by any nonzero combination
of evaluations maps \(E\) onto \(E\), on which \(\pi\) is nonzero.
The desired frequency bound follows.

The program computes the degree with powers saturated at the threshold.
It finds a monic irreducible polynomial by enumerating coefficients
and testing factor pairs over \(\Fp\). An irreducible polynomial of
the required degree exists by finite-field theory. The list length
and the sizes of all coefficient searches are polynomial in \(d+1\)
for fixed \(p,r\), since \(p^{e_0}\le p^{4r+1}(d+1)\).
Arithmetic in this representation and the construction of every
candidate row take only polynomial time in \(d+1\).

\subsection{Three tests per row}
In the following scores an ordered tuple may repeat records.
For an ordered list of \(j\) columns of length \(d+1\), let its
minor count be the number of \(j\)-element coordinate sets on which
the induced square matrix is nonsingular. This count is positive
exactly for an independent list. It is zero if \(j>d+1\).

\begin{description}[leftmargin=2.6em,style=multiline,labelwidth=2em]
\item[\(\Sa\)] Count ordered collisions of different keys on the
same source side, summed over both sides, using the full current label.
\item[\(\Sb\)] Group the keys in each of the three lists separately by
their current labels. In each bucket sum the minor counts of its
ordered \(r\)-tuples of digit vectors. Add over buckets and lists.
\item[\(\Sc\)] In each current cell at \((c,e)\), sum over ordered
\(r\)-tuples of records the minor count of the \(2r\) columns
\(\vx(a_1),\res_1,\ldots,\vx(a_r),\res_r\). Add over cells.
\end{description}

The three initial bounds are \(2n^2\), \(3n^r\binom{d+1}r\)
and \(n^{2r+1}\binom{d+1}{2r}\).
After the high and middle rows are fixed, a fourth score \(\Sp\)
replaces \(\Sb\). It is a nonnegative weighted count of possible
correction records. Each carries a nonzero residual and survives
a new tail row only if that row kills its residual. Section~\ref{sec:probe}
constructs these records and computes the score without listing them.

\begin{table}[htbp]
\centering\small
\caption{Maximum accepted ratio of new score to old score.
An omitted score is unused. Each test is an integer comparison
after clearing the denominator.}\label{tab:tests}
\begin{tabular*}{.87\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
Next row&\(\Sa\)&\(\Sb\)&\(\Sp\)&\(\Sc\)\\
\midrule
High   & \(8/p\)& \(8p^{1-r}\)& --- & \(8p^{1-2r}\)\\
Middle & \(8/p\)& \(8p^{1-r}\)& --- & \(8p^{-r}\)\\
Tail   & \(8/p\)& --- & \(8/p\)& \(8p^{-r}\)\\
\bottomrule
\end{tabular*}
\end{table}

For each active test the average new score over the entire row list
is at most one quarter of the displayed bound times the old score.
For \(\Sa\), a nonzero difference has to vanish. For \(\Sb\),
an independent \(r\)-tuple must take a common value, with \(p\)
possible choices. For \(\Sc\) at a high row, all \(r\) residuals
must vanish under the new row and the \(r\) left columns have to agree
there. After the high rows, the cell address stays fixed. Only the
\(r\) vanishing tests remain. For \(\Sp\), use the nonzero residual
of each record. These are all consequences of the same frequency
bound. A zero old score remains zero. The union bound leaves at
least one passing candidate, since each of three tests excludes at
most one quarter of the list.

The program takes the first candidate passing all active tests.
It evaluates \(\Sc\) only after passing the other two.
The averaging argument applies to the complete list, even though
the expensive test is executed on a subset.

\step{Implementing the scores}
Use the current labels to count collisions. For \(\Sb\), fix
\(r\) coordinates and tabulate frequencies by bucket and by the
restriction to those coordinates. An ordered \(r\)-tuple of restricted
types contributes the product of its frequencies if its determinant
is nonzero. For \(\Sc\), fix \(2r\) coordinates. For each pair of
source types use their two indicators in~\eqref{eq:weighted}.
The output is their joint frequency in every cell. Knowing the target
also determines the restricted residual. Thus the same
determinant-and-product rule applies inside each cell.
Use the increasing tuple for each coordinate set, rejecting other
tuples. The number of types per set is constant. These tests use
\(\poly(\log(n+2))\) calls and \(O((n+nR)\poly(\log(n+2)))\)
additional work up to the cost of maintaining labels and groups.
The program charges the trials, including rejected ones. It computes
the indicators and reads the resulting weighted cells from memory.

\subsection{Consequences for every input}
Let \(d_{\rm all}=d_H+d_D+d_Y\).
Iteration of Table~\ref{tab:tests} gives
\begin{align}
 \Sa_{\rm end}\,RDY_* &\le 2n^2\,8^{d_{\rm all}}, \label{eq:coll}\\
 \Sb_{\rm mid}\,(RD)^r &\le
       3n^r\binom{d+1}r\,8^{d_H+d_D}RD, \label{eq:bucket}\\
 \Sc_{\rm end}\,(R^2DY_*)^r &\le
       n^{2r+1}\binom{d+1}{2r}\,8^{d_{\rm all}}R . \label{eq:cert}
\end{align}
In a bucket of \(b\) distinct keys, there are at least
\(\max(0,b-p^r)^r\) independent ordered tuples. Each choice
excludes at most the \(p^r\) vectors in the span of the previous ones.
It follows from~\eqref{eq:bucket} that all three lists, grouped by
high and middle labels, have bucket length at most
\begin{equation}\label{eq:cap}
                        B_* = z^{832\,002}.
\end{equation}
Indeed \(z^{15\,168\,000}\le RD\le z^{15\,168\,005}\).
The row counts of each separately rounded segment are at most
\(ma_0\), since \(p\ge2^{P_0}\). Thus \(8^{d_H+d_D}\le z^{15}\).
For sufficiently large \(n\) the binomial in~\eqref{eq:bucket}
is at most \(n\). Using \(n\le z^\rho\) bounds \(\Sb_{\rm mid}\)
by \(z^{832\,001r}\), and \(p^r\le z^{832\,001}\) eventually.
This proves~\eqref{eq:cap}. This bound holds before the first
tail trial and throughout the tail phase.

\begin{lemma}\label{lem:cell}
For the selected projection, every retained cell has at most \(2p^r\)
distinct residuals, uniformly over all sufficiently large inputs.
\end{lemma}
\begin{proof}
We have \(RD\le n\), \(Y_*\le n^2\) by~\eqref{eq:scale} and the grid.
Since \(p\ge512\), \(8^{d_{\rm all}}\le n\).
We may also assume \(\binom{d+1}{2r}\le n\).
The right side of~\eqref{eq:cert} is then at most \(n^{2r+4}\).
The factor multiplying \(\Sc_{\rm end}\) is at least
\(X^{2r}\ge n^{2r+6}\), by \(r=3\rho\).
The score is a nonnegative integer, so it vanishes.

Choose one retained record for each distinct residual in a cell.
Their full left labels are distinct. In fact a common label would
determine the same left key by injectivity, and the complementary
right label would determine the same right key. From more than \(2p^r\)
records we could select \(r\) with independent residuals and independent
full left labels. At each choice the two forbidden spans exclude
at most \(p^r\) records each. The \(2r\) original columns of these
records would be independent. Apply the full projection to a linear
relation to eliminate the residual columns, use independence of
the left labels, then use independence of the residuals.
This forces a nonzero minor, contradicting \(\Sc_{\rm end}=0\).
\end{proof}

This proves the support hypothesis of Lemma~\ref{lem:recover}.
The scans of removed keys require only
\(O(n(1+\Sa_{\rm end})\poly(\log(n+2)))\) time per carry.
All three bounds were obtained by row selection. No condition on
a supplied projection is imposed on the input.

\section{A four-position encoding}\label{sec:block}

We now construct the evaluator for~\eqref{eq:weighted}. This section
concerns a single fixed block. It gives an address system for numeric
pairs and two bounds on the cost of changing addresses. We use Liu's
ordinary sites~\cite[Section 6 and Appendix C.1]{liu} with a prescribed
histogram of the actual subsets of four positions.

Write \(\Ff_0,\Dd_0\) for the one-block parts of \(\Ff,\Dd\).
Split \(\Ff_0\) into its header and remaining coordinates, and
\(\Dd_0\) into tag and remaining coordinates. The numeric object to
encode is
\[
       ((r_F,r_D),u)\in(\Ff_0\oplus\Dd_0)\times\Ff_0.
\]
Think of \(r_F,r_D\) as target coordinates and \(-u\) as the
\(\Ff_0\)-coordinate of a right key. The corresponding coordinate
of the left key is \(r_F+u\). Define
\[
 \begin{gathered}
 \mu=.204,\qquad q=\mu+s=.26545,\qquad
 V=2f_0+\delta-s=1.20395,\\
 U=V-\mu,\qquad G_0=U+q=2f_0+\delta=1.2654 .
 \end{gathered}
\]
The aim is a shared header on the left and output legs, and a
controlled number of binary completions when a right key from a
different address contributes to a request.

\subsection{Sites, addresses and translations}
Put \(l=M/640\,000=25m\). A physical bit string consists of
\(N_0=192\,632l\) sites, each with four positions indexed by
\(\Ftwo^2\). For each tag \(t\in\Ftwo^{sM}\) fix an assignment of
a nonempty proper source subset to each site. Its complement is the
row subset. \emph{Each particular subset} of size \(1,2,3\) occurs
respectively \(31\,853l,\,1\,568l,\,13\,953l\) times. Thus the source
string \(b\) uses \(f_0M=313\,664l\) bits and the row string \(a\)
uses \((f_0+\delta-s)M=456\,864l\) bits. Their union is a string
\(w\) of \(VM\) bits.

Use a common \(\Fp\)-linear map \(P\) on the vector of site weights
(numbers of one bits). Use two further linear maps \(J_a,J_b\) on
the bit positions, putting zeros off the respective subsets. Fix an
injection \(\iota\) of tags into the numeric tag segment. Before a
translation, encode by
\begin{equation}\label{eq:encode}
\begin{aligned}
 u&=(P\wt(b),J_b b),\\
 (r_F,r_{D,\mathrm{rest}})&=(P\wt(a),J_a a),\qquad
 r_{D,\mathrm{tag}}=\iota(t).
\end{aligned}
\end{equation}
The coordinates of \(J_a a\) fill both remaining segments of the row.
For each map on each side at each tag fix one preimage of every image.
Only these inverses are used. Once \(t\) is given, the two inverses
can be looked up separately. The header of \(r_F+u\) is \(P\wt(w)\).

A binary linear map \(\psi:\Ftwo^{\mu M}\to(\Ftwo^2)^{N_0}\)
acts by translating positions within sites. It preserves \(\wt(w)\).
Keep only words with trivial stabilizer. Fix a representative \(o\)
of each free orbit and use the unique \(v\in\Ftwo^{\mu M}\) carrying
\(o\) to \(w\). We also discard overly frequent headers, as specified
below. The address is
\[
       (o,\sigma),\qquad \sigma=(v,t)\in\Ftwo^{qM}.
\]
The address of \(o\) includes its header. Inverting an address entails
checking that both strings are the chosen preimages and that the
orbit and header tests pass. An invalid address contributes zero.

\subsection{Two simultaneous bounds}
Given a displacement \(y\in\Ftwo^{\mu M}\) and a change of tag
\(t\) to \(t'\), let \(S_t\) be the old set of source positions and put
\begin{equation}\label{eq:overlap}
 J=\abs{S_{t'}\setminus\psi(y)S_t}.
\end{equation}
Here \(\psi(y)S_t\) denotes the translated set. Given the old row
and the new source, there are \(J\) shared positions to check and
\(J\) missing positions to fill, since the source sets have equal
size. In particular at most \(2^{VM-J}\) pairs of strings agree, each
with \(2^J\) completions before validity tests.

\begin{lemma}\label{lem:block}
For fixed \(p\) and all sufficiently large \(m\), one block can
simultaneously have the following properties, with
\(\epsilon=1/P_0\).
\begin{enumerate}
\item At most \(2^m\) additive translations of the set of admitted
numeric objects cover the entire numeric space. Each object has
a designated first covering translation.
\item At most \(2^{(U-\lambda)M+m}\) retained orbit representatives
have any specified header.
\item For independent uniform \(t,t',y\), including the zero
displacement, the same design satisfies
\begin{equation}\label{eq:blockmom}
  \E 2^{-J}\le 2^{(-q+\epsilon)M},
  \qquad
  \E 2^J\le 2^{(.331V+\epsilon)M}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Choose the layouts independently and uniformly subject to the
histogram. Choose the binary linear map uniformly. For a nonzero
\(y\), each site receives an independent uniform translation. On a
uniform four-bit string the probability of being fixed at a site is
\((1+3/4)/4=7/16\). Thus the expected nonfree fraction is at most
\(2^{130560l}(7/16)^{192632l}\), which tends to zero exponentially.

\step{Equal tags}
At a site with one or three source positions, the local contribution to
\(J\) is 0 or 1 with probabilities \(1/4,3/4\). With two positions the
values are 0 or 2 with equal probability. Thus for nonzero \(y\)
the inverse moment per site is \(5/8\) and the forward moment is at
most \(5/2\). Use
\((5/8)^{192632}\le2^{-130560}\), and include \(y=0\)
separately with probability \(2^{-130560l}\). The probability of
equal tags supplies the further factor \(2^{-39328l}\).

\step{Different tags}
Fix the translated old layout. Write \(c_A\) for the prescribed
multiplicity of a particular mask \(A\), divided by \(l\).
Sample each new mask \(B\) independently with probability
\(c_B/192632\), then condition on the histogram. Its exact histogram
has probability at least \((N_0+1)^{-14}\). Indeed it is a mode of the
multinomial law, by moving a unit from an overfull to an underfull
entry, and there are at most \((N_0+1)^{14}\) histograms.
For either sign one may multiply the local factor by
\(u_{|B|}/u_{|A|}\), since the extra factors cancel on the required
histogram. Dropping the conditioning costs only the displayed
polynomial.

For the inverse moment take \(u=(446,667,1000)\). The three local
expectations \(b_i\) for \(|A|=i\) are obtained by the fourteen-term sum
\[
 b_i=\frac{\sum_B c_B\,2^{-|B\setminus A|}u_{|B|}}
                  {192632\,u_i}.
\]
For reproducibility, the three numerators after multiplying by 8
are the entries of
\[
 \begin{pmatrix}20&18&7\\24&26&12\\28&36&20\end{pmatrix}
 \begin{pmatrix}31853\cdot446\\1568\cdot667\\13953\cdot1000\end{pmatrix}.
\]
Clearing the positive denominators gives the integer check
\[
  2^{169888} b_1^{127412}b_2^{9408}b_3^{55812}\le1 .
\]
For the forward moment use \(u=(4,3,2)\) and replace
\(2^{-|B\setminus A|}\) by \(2^{|B\setminus A|}\). The same enumeration
bounds each local expectation by \(5/2\). Also \((5/2)^{250}\le2^{331}\).
These exact checks are in \code{OrbitLocal} and \code{OrbitRates}.
The forward bound over all sites is at most \(2^{.331VM}\) before
the polynomial factor.

Combining the two tag cases incurs a factor at most
\((N_0+1)^{14}+2\) in either estimate. Normalize the two moments and
the nonfree fraction by their respective expectation bounds and
minimize the sum. Some design has all three within a factor of three
of the bounds. For sufficiently large \(m\) we obtain~\eqref{eq:blockmom}
and a nonfree fraction at most \(1/5\,120\,000\).

\step{Distinct images}
We justify the density of the encoding even though the two maps share
a header. For either side let \(b'\) be its number of bits. For each
site count the number \(a\in\{1,2,3\}\) of patterns with the same
weight as a uniform pattern on that side. Assign score \(0,800,1268\)
to these three cases. Then \(a^{800}\le2^{\mathrm{score}}\).
The expected site scores for widths \(1,2,3\) are \(0,400,951\).
Using the fixed histogram, their sum is at most
\[
          800(b'-242560l)-40000l
\]
on either side. The independent bounded scores have total variance
\(O(l)\). Thus for large \(l\) at least half the strings have score
sum at most \(800(b'-242560l)\). For these strings a weight vector
has at most \(2^{b'-\lambda M}\) preimages.

Choose \(P,J_a,J_b\) as independent uniform linear maps into the
corresponding field spaces. For two different strings with different
weight vectors, collision probability is at most \(2^{-b'}\).
Different weights stay different in \(\Fp\). For equal weight vectors
the remaining positions still give a bound \(2^{-(b'-\lambda M)}\).
The latter class has at most \(2^{2b'-\lambda M}\) ordered pairs among
the selected strings. Adding the diagonal, the expected collision
count is at most \(3\cdot2^{b'}\). These expectations add across the
two sides even with a common \(P\). Choose maps with the tag average
of the two normalized counts at most six. At least half the tags
then have both normalized counts at most 200. For such a tag,
Cauchy--Schwarz gives at least \(2^{b'}/800\) different images
on each side.

\step{Headers and the covering list}
For each good tag the product of the two inverse tables therefore
supplies at least \(2^{VM}/640000\) different physical words.
Discard the nonfree ones. Let \(H_0,A_0,B_0'\) denote the block
header space and the two remaining row and source spaces, respectively.
Discard also headers attained by more than
\(5\,120\,000\,|A_0||H_0||B_0'|\) physical words. The number of
numeric pairs per fixed header is at most \(|A_0||H_0||B_0'|\),
because either header summand determines the other. Thus this
discard removes at most \(2^{VM}/5\,120\,000\) pairs per tag.
After both discards at least \(2^{VM}/1\,280\,000\) remain for each
good tag. Dividing the header threshold by the free orbit size gives
at most \(5\,120\,000\,p^4\,2^{(U-\lambda)M}\) representatives per
header, as required for large \(m\).

The full numeric space has size at most \(p^6\,2^{(V+s)M}\) by
rounding its field segments. Including the tag injection, the admitted
fraction is at least \(1/(2\,560\,000\,p^6)\). Averaging over additive
translations shows that some translation covers at least this fraction
of what is still uncovered. Repeating gives a cover of size \(O_p(M)\),
at most \(2^m\) for sufficiently large \(m\). Assign each object to the
first translation covering it.
\end{proof}

All these are fixed finite choices. For a product of blocks the cover
and first-cover rule are taken coordinate by coordinate. In a given
translation we install \emph{all} admitted contributions. We use the
first-cover rule only to assign reads. Discarding contributions on the
basis of who owns their unmerged read would change the sums after
merging.

\section{Merging prescribed entries}\label{sec:merge}
We use the block construction for every selected prefix, including
prefixes for which no tail row has yet been chosen. Write the current
labels on a left key, a right key and a target as
\[
 (e_S,e_F,a_D,a_Y),\qquad (b_S,b_F,b_D,b_Y),\qquad
 (r_S,r_F,r_D,c_Y).
\]
The four coordinates range over \(\Ss,\Ff,\Dd\) and a tail prefix
of size \(Y\). In the high and middle stages pad unused coordinates
by zeros. The high entries that will be read are the zero-padded
ones. A row in memory always has the full stride \(R\).
Throughout this section the arrays \(A,B\) stand for sums of the
current source weights at the indicated labels. A tail product
\(*\) denotes convolution on the current additive tail group.

\subsection{Direct names and an exact identity}
Let \(d_S=\dim\Ss\), \(b_p=\lfloor\log p\rfloor\) and
\(\ell=b_p d_S\). Encode each direct coordinate by an origin
\(0\) or \(2^{b_p}\) and \(b_p\) bits. For a vector of origins
\(\theta\) and a binary name \(\xi\) of length \(\ell\), write
\[
                   D_\theta(\xi)=\theta+\langle\xi\rangle ,
\]
with the bits in each coordinate interpreted as a little-endian
integer. A name is valid if the ordinary sum in each coordinate is
less than \(p\). Every field vector has exactly one valid encoding
over all origins. For \emph{fixed} origins, even the map on all
names reduced modulo \(p\) is injective, since the difference of
two offsets within one coordinate has magnitude less than \(p\).

Fix \(e_S\), the origins and a tuple of covering translations.
For a request with target \(c\) and high label \(e=(e_S,e_F)\)
use the name and the covered object
\begin{equation}\label{eq:receiver}
  D_\theta(\xi)=2r_S-e_S,\qquad
  ((r_F,r_D),u),\quad u=e_F-r_F .
\end{equation}
Use the first covering translation in each block, and recover the
address \((o,\sigma)\) from the designated inverses. In the other
direction, for a valid address decode \(r_F,r_D,u\) including the
translation. Its unmerged array entry is
\begin{equation}\label{eq:unmerged}
  T_{\xi,o,\sigma}
   =\sum_{a_D+b_D=r_D}
      A(e_S,r_F+u,a_D,\cdot)*
      B\big((D_\theta(\xi)-e_S)/2,-u,b_D,\cdot\big).
\end{equation}
This is zero when the direct name or the address is invalid.
Here \(o,\sigma\) encompass all blocks and \(\sigma\) has \(qMa_0\)
bits. In~\eqref{eq:receiver} the right direct coordinate is
\(r_S-e_S\), and its other high coordinate is \(r_F-e_F\).
Thus the entry of~\eqref{eq:unmerged} at \(c_Y\) is precisely
the requested sum~\eqref{eq:weighted}.

Choose one binary linear map
\(F_*:\Ftwo^\ell\to\Ftwo^{qMa_0}\), constructed in
Section~\ref{sec:probe}. Let \(G_j\) be the span of the first \(j\)
standard basis vectors in \(\Ftwo^\ell\), for \(0\le j\le\ell\).
In the actual computation we sum entries by the key
\begin{equation}\label{eq:merge}
        \big(\xi\bmod G_j,\ o,\ \sigma+F_*\xi\big).
\end{equation}
The coset is just the last \(\ell-j\) bits. Besides its own entry,
a request receives exactly the terms with
\begin{equation}\label{eq:movement}
   \xi'=\xi+g,\qquad o'=o,\qquad
   \sigma'=\sigma+F_*g,\qquad 0\ne g\in G_j .
\end{equation}
These additions are binary. Every extra term has one such displacement.
At the corresponding field coordinates one has
\(e_S+2b_S=D_\theta(\xi')\ne D_\theta(\xi)=2r_S-e_S\).
In particular the residual of a foreign term is nonzero.
This simple test remains valid when \(F_*g=0\).

\subsection{Computing the merged array over the rationals}\label{sec:interpolate}
We explain how to obtain all keys~\eqref{eq:merge} in a fixed coset
without generating the separate products~\eqref{eq:unmerged}. Use
the interpolation principle of~\cite{liu,lm}. For \(a,b,t\in\Fp\)
we need a rational kernel
\begin{equation}\label{eq:kernel}
     \sum_\eta L_{\eta a}L_{\eta b}D_{t\eta}
                      =\ind[a+b=t].
\end{equation}
Use the \(2p-1\) points \(0,\ldots,2p-2\) for evaluation of
polynomials of degree at most \(2p-2\), with \(L_{\eta a}=\eta^{\bar a}\)
and \(\bar a\) the least nonnegative representative. In the inverse
Vandermonde matrix add the coefficient rows at \(\bar t\) and
\(\bar t+p\), taking a missing row as zero. Their sum is \(D_{t\eta}\).
The product of two monomials proves~\eqref{eq:kernel}. Use tensor
products of this pair of matrices on the middle and tail axes.
We retain the factor \(2p-1\) per coordinate in the cost.
On binary labels use the Walsh characters
\(\chi_\omega(\sigma)=(-1)^{\omega\cdot\sigma}\) and invert by the
same matrix divided by the number of labels.

It suffices to describe an untranslated block. More precisely,
if a translation adds \((\Delta_F,\Delta_D,\Delta_u)\) to
\((r_F,r_D,u)\), read the left array with offsets
\(\Delta_F+\Delta_u,\Delta_D\) and the right one at
\(-(u+\Delta_u)\). The physical table can then be identical for
every translation. Fixing a tail evaluation coordinate, denote the
transformed arrays along the middle coordinates by hats. Within a
direct coset form
\begin{equation}\label{eq:right}
 B'(\omega,u,\eta)=
 \sum_{\xi\ \mathrm{valid\ in\ coset}}
    \chi_\omega(F_*\xi)\,
    \widehat B\big((D_\theta(\xi)-e_S)/2,-u,\eta\big).
\end{equation}
For each \(o,\omega\), compute
\begin{equation}\label{eq:scalar}
    \sum_{\sigma\ \mathrm{valid\ at}\ o}\ \sum_\eta
       \chi_\omega(\sigma)D_{r_D,\eta}\,
       \widehat A(e_S,r_F+u,\eta)\, B'(\omega,u,\eta).
\end{equation}
The three numeric quantities \(r_F,r_D,u\) here are determined by
the decoded \((o,\sigma)\). Expanding~\eqref{eq:right}, the inverse
Walsh transform selects \(\sigma+F_*\xi\). Equation~\eqref{eq:kernel}
performs the middle-coordinate test. Inverting the tail transform
performs the tail convolution. Hence the result is exactly the sum
specified by~\eqref{eq:merge}, including its signs and multiplicities.

\step{The constant table}
The input, output and other input indices in~\eqref{eq:scalar} are
\[
           (r_F+u,\eta),\qquad(o,\omega),\qquad(u,\eta,\omega).
\]
The header of the first index equals the header stored in \(o\).
For each block one may tabulate the sum of
\(\chi_\omega(\sigma)D_{r_D,\eta}\) over the valid local labels
giving the specified numeric indices. The test for validity and the
two matrix entries factor over blocks. The full coefficient is
therefore a product of these fixed one-block coefficients.
The only map that can mix blocks, \(F_*\), has already been used in
the right input~\eqref{eq:right}. This factorization is what permits
one fixed small-rank formula to serve a growing number of blocks.

\step{Which level to use}
For a tail prefix of size \(Y\), choose the largest \(j\le\ell\)
satisfying \(2^jY_*\le Y2^\ell\), or zero if no such \(j\) exists.
This is an integer comparison. Always
\begin{equation}\label{eq:discount}
  2^{\ell-j}Y\le 2Y_*,\qquad
  j>0\ \Longrightarrow\ 2^j/Y\le 2^\ell/Y_* .
\end{equation}
There are \(2^{\ell-j}\) cosets, each costing a tail transform.
At \(j=0\) the merging is exact and there is no foreign term.
This case covers all incomplete high and middle prefixes, with
\(Y=1\). At full length \(j=\ell\), so only one coset remains.
The second inequality in~\eqref{eq:discount} will pay for the
expanded correction terms.

\section{Counting and removing the extra terms}\label{sec:probe}

There are two distinct costs. One is finding a pair of compatible
right and target records. The other is listing possible left
completions. We control the first using the geometry of the bit
positions and the second by testing prospective projection rows.
This distinction is essential when many true pairs have the same
target.

\subsection{One shift map for every level}
Let \(M_-,M_+\) be the two single-block moments in
\eqref{eq:blockmom}, in that order. For \(g\ne0\) write the image
\(F_*g\) in each block as a displacement of positions and an
additive change to the tag. For a tuple of receiving tags \(t\),
let \(\cross(g,t)\) be the sum of the crossing counts~\eqref{eq:overlap}
over blocks. Write \(|g|\) for Hamming weight. We choose \(F_*\)
to satisfy
\begin{align}
 \sum_{g\ne0}2^{-|g|}\E_t 2^{-\cross(g,t)}
     &\le 2(3/2)^\ell M_-^{a_0}, \label{eq:neg}\\
 \sum_{g\ne0}2^{ |g|}\E_t 2^{ \cross(g,t)}
     &\le 2\cdot3^\ell M_+^{a_0}. \label{eq:pos}
\end{align}
The sums may subsequently be restricted to any \(G_j\).

For the proof, choose each entry in an \(a_0\)-by-\(\ell\) matrix
independently and uniformly from the fixed binary group of one
displacement and one tag change. A nonzero \(g\) has a uniform image,
independently across blocks. Averaging the two left sides and
using the binomial theorem gives at most the right sides without
the factor two, since the zero displacement is omitted. Normalize the two terms by these latter bounds and minimize
their sum by conditional expectation.

The program implements this minimization deterministically. Fix entries
in a prescribed order. For each possible value of the current
entry, scan all nonzero \(g\). In a block where an unset entry has
coefficient one in \(g\), the block image is uniform. Else use its
known value. In either case the average over one block of tags
is a fixed lookup. Multiply the block factors and add the terms.
There are only \(a_0\ell\) choices to fix and a constant alphabet.
All factors for a given sign can use a common fixed denominator
per block, and the Hamming weights cost at most another \(\ell\)
binary digits. Clearing denominators, including the two normalizers,
therefore gives integers of \(O(a_0+\ell+1)\) bits with fixed
constants. Take a minimizing entry at each step. The total work
is \(2^\ell\poly(\log(n+2))\). The stored matrix is reused for all
carries and all trial rows. The program constructs it before selection.

\subsection{Two dictionaries for a displacement}\label{sec:dictionary}
Fix \(0\ne g\in G_j\), the origins \(\theta\), a tuple of translations
and the receiving tags \(t\). There is no loop over \(e_S\) in this
search. We describe a pair of dictionaries. All vectors except bit
strings and addresses use field arithmetic. Let \(c,b\) be a target
and a right key with the coordinates of Section~\ref{sec:merge}.

\step{The right dictionary}
Let \(I\) be the restriction of \(\xi\) to the complement of the
support of \(g\), extended by zeros. Adding the two encodings in
\eqref{eq:movement} as field vectors gives
\begin{equation}\label{eq:double}
  2(r_S+b_S)=D_\theta(\xi)+D_\theta(\xi+g)
               =2\theta+\langle g\rangle+2\langle I\rangle .
\end{equation}
For each target enumerate the \(2^{\ell-|g|}\) choices of \(I\).
The equation gives the required \(b_S\). Conversely for a given
pair there is at most one \(I\), by injectivity of the offsets and
invertibility of 2.

Using the inverse of~\eqref{eq:encode} for the receiving tag, read
the old row from \(r_F,r_D\), undoing the translation. Use the new
tag specified by \(F_*g\) to read the new source from \(-b_F\).
Translate the old row's positions by the prescribed displacement.
The \(\cross=\cross(g,t)\) common bits have to agree. Group the
right records by \(b_S\) and their common bits. A target can thus
find the whole compatible group using~\eqref{eq:double} and its
row bits. Eligibility fields exclude failed inverses. The numeric
tag of the target must also match \(t\) after translation.

\step{The left dictionary}
The unknown bits comprise the \(|g|\) positions of the direct name
and the \(\cross\) omitted positions of the new row. Denote the
completed new numeric row by \(r'_F,r'_D\), with the translation
restored, and put \(u'=-b_F\). The required left label is
\begin{equation}\label{eq:ticket}
  \big(2r_S-D_\theta(\xi),\ r'_F+u',\
                     r'_D-b_D,\ c_Y-b_Y\big).
\end{equation}
The unspecified direct bits contribute their negative binary
value. By linearity of~\eqref{eq:encode}, the unspecified row bits
contribute a fixed linear image to the two middle entries. The
remaining part is known from the compatible pair. In particular
we have a decomposition into a known key and a correction vector
depending on the free string alone.

For each left key and every free string, store the left label
minus this correction vector. Retain both indices, even when two
different strings give the same vector. Each compatible pair probes
this dictionary once using its known key. A match in the second
dictionary is called a \emph{return}. Counting the length of the
matching group takes no scan of its members. A version which
actually subtracts contributions iterates over the group.

\begin{lemma}\label{lem:correction}
Every return has nonzero residual. For the chosen level, after the
validity and ownership checks, subtracting the product of the two
source weights once per accepted return gives~\eqref{eq:weighted}.
\end{lemma}
\begin{proof}
Write \(e_S\) for the first coordinate in~\eqref{eq:ticket}.
Equations~\eqref{eq:double} and~\eqref{eq:ticket} imply
\[
  2(e_S+b_S-r_S)=D_\theta(\xi+g)-D_\theta(\xi)\ne 0 .
\]
This applies even when the ordinary integer encoded by some
coordinate would lie outside its permitted interval.

For a return, reconstruct the old and new names and the new physical
word. Undo the position translation to obtain the old word. Test
valid names, side inverses, the free-orbit and header conditions,
the two decoded objects, their common representative, the address
change~\eqref{eq:movement}, first ownership of the receiving object,
and the label equations including the tail. The old source part
gives \(u\) and hence the unique receiving \(e_F=r_F+u\).
An accepted return is precisely an extra contribution to that
request. Conversely an extra contribution fixes both names,
both words, the origins, the owning translation, \(g\), the receiving
tags and both free strings. Its three original key records thus
produce a single accepted return. This bijection counts contributions
before multiplication by weights and permits arbitrary cancellation.
\end{proof}

\subsection{Counting without expansion}
We give estimates in powers of \(z\), keeping the margins needed
for the later machine bounds. A pass, for a given \(g\), fixes
\(\theta\), the translation tuple and the receiving tags.
The number of passes is at most
\[
    Z_0= z^{983\,202},
\]
because origins and translations cost at most \(z\) each and the
tags have \(983\,200\log z\) bits.
Put
\[
  N_1=|\Ss|\,2^\ell\,2^{VMa_0}D B_*^2\le z^{31\,016\,808}.
\]
For a fixed pass the number of compatible target and right records
is at most
\begin{equation}\label{eq:match}
                 N_1\,2^{-|g|-\cross(g,t)}.
\end{equation}
Indeed there are at most \(|\Ss|2^{\ell-|g|}\) direct choices,
at most \(2^{VMa_0-\cross}\) compatible row and source strings,
and \(D\) choices for the right middle label. For each pair of
specified high and middle labels the two bucket sizes cost at most
\(B_*^2\), by~\eqref{eq:cap}. There is no need to condition the
bucket bound on any tail digits.

For a level \(j\), use~\eqref{eq:neg} and~\eqref{eq:pos} to bound
the total numbers of compatible pairs and of left dictionary entries
by
\begin{align}
        &2 N_1 Z_0 (3/2)^\ell M_-^{a_0}, \label{eq:pairbill}\\
        &2 n Z_0\,3^\ell M_+^{a_0}, \label{eq:dictbill}
\end{align}
respectively. These estimates first sum over all tags and then over
displacements. Both quantities are at most \(z^{29\,369\,400}\).
In fact \(2^\ell\le z^{2\,763\,201}\) and
\((3/2)^{200}\le2^{117}\), giving
\((3/2)^\ell\le z^{1\,616\,500}\) and
\(3^\ell\le z^{4\,379\,701}\). The two block factors are at most
\(z^{1-4\,247\,200}\) and \(z^{6\,500\,001}\).
Charging even the constant two to one power of \(z\), the first
exponent is bounded by
\[
 31\,016\,808+983\,202+1+1\,616\,500+1-4\,247\,200
        =29\,369\,312 .
\]
The second exponent is smaller. Building the right groups and
making even the unsuccessful target probes contributes at most
\(2^\ell Z_0(2+n+n2^\ell)\) elementary records or probes.
The algorithm streams the passes. The simultaneous left dictionary
contains at most \(n2^{|g|+\cross}\) records. Since
\(\cross\le f_0Ma_0\), this is at most \(z^{26\,604\,800}\).
All lengths here count records before accounting for their key widths.

\subsection{A test for paying for returns}
Let \(W_j(Y)\) be the number of returns at level \(j\), with every
failed extension still included. At the start of the tail, each
compatible pair has \(2^{|g|+\cross}\) possible strings and at most
\(B_*\) left records per string. By~\eqref{eq:match} the exponential
factors cancel, so
\[
 W_j(1)\le 2^j Z_0N_1 B_*,\qquad W_0(Y)=0 .
\]
The fourth integer score in Table~\ref{tab:tests} is
\begin{equation}\label{eq:potential}
   \Sp(Y)=\sum_{j=0}^\ell 2^{\ell-j}W_j(Y),\qquad
   \Sp(1)\le(\ell+1)2^\ell Z_0 N_1 B_*
                  \le z^{35\,595\,215}.
\end{equation}
The one extra coordinate for a trial tail row only filters this
fixed collection by its test on the residual. Lemma~\ref{lem:correction}
justifies the nonzero-residual premise of the averaging argument.
The count version of the two dictionaries computes~\eqref{eq:potential}
by summing group lengths before any long list is opened.

After \(v\) accepted tail rows, or for a proposed \(v\)-th row
passing the first two tests, \(\Sp(Y)Y\le8^v\Sp(1)\), where
\(Y=p^v\). For the level of~\eqref{eq:discount} with \(j>0\),
\[
 W_j(Y)\le 2^{j-\ell}\Sp(Y)
          \le 8^v\Sp(1)/Y_*\le z^{29\,368\,018}.
\]
Here \(8^v\le z^3\) and \(Y_*\ge z^{6\,227\,200}\). At \(j=0\)
there is nothing to expand. Thus the cost of actually determining
\(\Sc\) is covered even when that last test rejects a candidate.
The final monomials use the same keys with zeros on removed
records, so their return lists obey the same bound.

\section{A fixed rational formula}\label{sec:tensor}
It remains to pay for~\eqref{eq:scalar}. An asymptotic rank statement
by itself would leave two issues. We need a formula over a field
that permits exact short-integer evaluation, and we need a schedule
with much less storage than the sum of all the work.

\subsection{The six labels}
Use sites \(0,1,2\) for the left input, output and right input of
the trilinear tensor in that order. Add an auxiliary site \(P\).
A label shared by a specified subset of sites means a common index
at those sites, summed over all its values. The label tensor has
coefficient one for agreement and zero otherwise. Independent labels
are combined by tensor product. A linear functional on \(P\) inserts
the desired scalar coefficient and removes that site.

For the product in Section~\ref{sec:interpolate}, the six labels
are in Table~\ref{tab:tensor}. The first three are shared by a pair
of ordinary sites and \(P\), and the last three by one ordinary site
and \(P\). The header is charged once as a shared index. All six
indices together let \(P\) decide which local labels are admissible
and sum their coefficients in~\eqref{eq:scalar}.

\begin{table}[htbp]
\centering\small
\caption{One-block label budgets. Put \(m'=M/40\,000=400m\).
Each final column entry is an upper bound on the number of bits,
with a common allowance \(e_b\).}\label{tab:tensor}
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}llrl@{}}
\toprule
Sites & Label & Ideal rate & Bit bound\\
\midrule
\(0,1,P\) & Header of \(r_F+u\) & \(\lambda\) & \(15160m'+e_b\)\\
\(0,2,P\) & Middle frequency \(\eta\) & \(\delta\) & \(11408m'+e_b\)\\
\(1,2,P\) & Walsh frequency \(\omega\) & \(q\) & \(10618m'+e_b\)\\
\(0,P\) & Rest of \(r_F+u\) & \(f_0-\lambda\) & \(4444m'+e_b\)\\
\(1,P\) & Orbit within the header & \(U-\lambda\) & \(24838m'+e_b\)\\
\(2,P\) & \(u\) & \(f_0\) & \(19604m'+e_b\)\\
\bottomrule
\end{tabular*}
\end{table}

We may take \(e_b\) equal to the number of middle field coordinates
per block plus \(\lceil\log(5\,120\,000p^4)\rceil\). This covers
the extra factor below two per field coordinate for interpolation,
the rounding of the field spaces and the representative bound in
Lemma~\ref{lem:block}. By increasing \(m\) at fixed \(p\), we have
\(e_b\le3m\). Here and below the allowance \(e_b\) is unrelated
to the row construction.

\begin{lemma}\label{lem:formula}
Let a rational tensor be obtained from the six shared labels of
Table~\ref{tab:tensor} by applying a fixed linear functional at \(P\)
and local restrictions. For some fixed \(k_0\ge1\), its \(k_0\)-fold
tensor power has a rational rank decomposition whose number of terms
is at most
\begin{equation}\label{eq:radix}
               B=2^{(50948m'+8e_b+2)k_0}.
\end{equation}
\end{lemma}
\begin{proof}
Pad the three ordinary index sets with zeros to a common finite
alphabet and restrict back after the decomposition.
We give the spectral argument, including the exact placement
inequality in Appendix~\ref{sec:geometry}. We use Strassen's spectral
duality and the price-preserving geometric realization as in
Zhou~\cite[Theorems 2.15 and 3.15(1)]{zhou}. For the field
\(\mathbb Q\), the asymptotic rank is the maximum of the normalized
spectral values. For a nonzero tensor take binary logarithms of those
values, called prices. A product adds prices and restriction cannot
increase price. A shared bit on all three original sites has price one.

Fix a spectral point. Its three sites can be realized by points
\(X_0,X_1,X_2\) in a complete CAT(0) space preserving the original
prices, with a consistent extension to further sites. We keep
the price scale of the original placement. The enlarged placement
can have a different normalization factor, as in
\cite[Lemmas 3.5--3.6]{zhou}. A shared bit
on two points costs their distance. On three it costs at most the
semiperimeter~\cite[Lemma 3.9]{zhou}. Repeating a site has the effect
of merging it. We can place the auxiliary site at a point \(Y\)
chosen for this spectral point. The original three-leg tensor, padded
by a trivial leg, costs the same at this enlarged placement and is a
restriction of the product of all six label tensors.

Write \(\bar s_i\) for the distance opposite \(X_i\) and
\(r_i=d(Y,X_i)\). Ignoring the common allowance, the six costs
sum to at most \(m'\) times
\begin{equation}\label{eq:price}
     b\cdot\bar s+w\cdot r,\qquad
     b=(5309,5704,7580),\qquad w=(17728,37727,30617).
\end{equation}
For instance the header contributes
\(15160(\bar s_2+r_0+r_1)/2\). Appendix~\ref{sec:geometry} shows
that \(Y\) can be chosen so that~\eqref{eq:price} is at most \(50948\)
and \(r_i\le1\). All \(\bar s_i\le1\) as well. Thus the three
two-site allowances cost at most \(3e_b\), and the three three-site
allowances at most \(9e_b/2\). This gives one bound
\(50948m'+8e_b\) for every spectral point, using the same placement
for all six labels at that point.

By duality this bounds the logarithm of asymptotic rank. The limit
of the \(k\)-th roots of the finite ranks now gives~\eqref{eq:radix}
for some positive \(k_0\). The zero tensor has a trivial formula.
The companion proof uses the fixed OpenAI tensor library~\cite{oai}
for the spectral machinery. In particular, \code{Word3.prices}
discharges the geometric premise used in \code{Word3.fixed_table}.
\end{proof}

\subsection{Short integers and one frequency at a time}
Apply Lemma~\ref{lem:formula} to the block of~\eqref{eq:scalar}.
Its three linear maps
can be padded to \(B\) by \(B\) arrays since the unpowered legs have
size at most \(2^{50616m'+3e_b}\). Clear the denominators in each
map by a positive integer. For \(v_0\) groups of \(k_0\) blocks, run
each map along one group coordinate at a time. The two forward
maps, pointwise product and output map evaluate the tensor power
with a known common multiplier. The multiplier is the product of
the three fixed scales raised to \(v_0\). Each coordinate pass costs
\(O(B^{v_0})\) operations, with the factor depending on \(B\)
absorbed in the constant. Each map alternates between its active
buffer and a shared scratch buffer. A third buffer retains the other
operand. The schedule therefore charges three padded buffers.

Apply the same principle to the evaluation and reconstruction matrices
in~\eqref{eq:kernel} and to Walsh inversion. Each axis uses fixed
integer coefficients with known positive scales. For \(O(\log n)\)
successive axes, the maximum absolute row sums multiply to
\(n^{O(1)}\). Grouping at most polynomially many entries, taking
a pointwise product of two such arrays and applying a second sequence
of linear maps also produces polynomial magnitude. This argument
bounds partial sums before cancellation. The final transformed
answer is an integer times the full scale by the kernel identity,
so the last divisions in the readback are exact.

For the space bound we distinguish a compact table over all tail
frequencies from the padded array needed at one frequency.
Pool right records by their binary shift in~\eqref{eq:right}
before transforming either bank. Apply the tail and middle
transforms and the forward Walsh transform on compact data.
At each tail frequency gather the two input slices, run the padded
formula, and retain only the compact output slice. Reuse the
padded workspace for the next frequency. Then invert the Walsh and
tail transforms on compact arrays.
In particular we never store all tail frequencies of the padded
\(B^{v_0}\) array simultaneously.

The fixed choices here depend on \(\kappa,h\) only. A finite rational
formula can be specified by its arrays of coefficients, whose identity
can be checked entrywise. The existence proof supplies one fixed
choice. The size-dependent extension field, row trials, first-cover
lookups, shifts, transformations and readback are all part of the
execution. The theorem gives no practical generator for the fixed
tables.

\section{Time and workspace on the Word RAM}\label{sec:budget}

We give the schedule and the numerical inequalities together. This is
important for two reasons. Expanding a return before its test could
consume the whole time budget. Storing the padded maps at all tail
frequencies could exceed the space budget.

\subsection{One dense invocation}
Set \(w_p=2p-1\). A group fixes \(e_S\), the origin vector, the
covering translation tuple and the direct coset. We have at most
\(z^{2\,763\,201}\) choices for \(e_S\), at most \(z\) origins
and at most \(z\) translation tuples. There are at most
\(2^\ell\le z^{2\,763\,201}\) cosets. More precisely, at tail depth
\(v\), by~\eqref{eq:discount},
\[
 2^{\ell-j} w_p^v
  \le 2^v\,2Y_*
  \le z^{6\,227\,203}.
\]
Thus the group count is at most \(z^{5\,526\,404}\) and the number
of group--frequency pairs at most \(z^{8\,990\,406}\).

To load a group, scan the source keys. On the left, a direct-coordinate
test and the inverse translation suffice. On the right,
\(e_S+2b_S\) determines a unique valid direct name and origin.
Check the coset and place the weight at its shifted binary address
\(F_*\xi\) in the right bank. Repeated addresses add.
A Walsh transform on this bank implements the character sum
in~\eqref{eq:right}. This avoids a separate scan over names for
each coefficient. Stored bit strings of the fixed blocks are
converted to indices by a fixed table. The variable tuples are
indexed by mixed-radix arithmetic on at most logarithmically many
coordinates.

Let \(B\) be the padded rank in~\eqref{eq:radix} and put
\(B_c=2^{(50616m'+3e_b)k_0}\). The compact version has \(B_c\)
as an upper bound on any one of its three alphabets. Direct
substitution gives
\begin{align}
 B^{v_0}&\le z^{20\,379\,226},
 & B_c^{v_0}&\le z^{20\,246\,409}, \label{eq:padded}\\
 w_p^v&\le z^{6\,227\,202},
 & w_p^v B_c^{v_0}&\le z^{26\,473\,611}. \label{eq:compact}
\end{align}
For example \(50948\cdot400+8\cdot3+2=20\,379\,226\).
There are \(O(v_0+v+1)\) coordinate passes per frequency. Multiplying the padded bound by the group--frequency
bound gives the exponent \(29\,369\,632\) in base \(z\).
We can charge one more power for the pass count, since
\(v_0+v+1\le3z\). For intermediate compact transforms one coordinate
at a time, the larger of its input and output alphabet bounds
the temporary axis. The middle transform expands \(p\) to \(2p-1\),
Walsh preserves length and the tail sizes are bounded by~\eqref{eq:compact}.
Consequently compact data for all frequencies of a group and the
padded workspace for one frequency suffice. The physical panel
uses at most \(119z^{26\,473\,611}\) words including the record
buffers, with further caller data accounted for below.

\step{Requests and rescans}
For a fixed \(e_S\), a group scans the targets and the
\(|\Ff|\) possible values of \(e_F\). It computes the owner and the
address, and updates the target array only for its own requests.
Over all groups, the scan length is at most
\[
    z\cdot z\cdot z^{2\,763\,201}\,nR
        \le z^{29\,368\,005}.
\]
This estimate includes the rescans. The factor \(|\Ss|\) for
the outer loop over \(e_S\) is already in \(R\).
Scanning both source lists per group costs at most
\(2nz^{5\,526\,404}\) records. Thus the dense computation, loading
and reading have a combined work bound \(O(z^{29\,369\,633})\)
apart from fixed powers of the bit width. The target array itself
uses \(n_C R\le z^{26\,604\,802}\) words. The program finishes all
dense additions to this array before the pass that subtracts
foreign terms.

\subsection{Physical data structures and control}
Here are details of the conversion from array operations to the
bounded program. A record of logarithmically many field or binary
coordinates fits a fixed number of words for the fixed parameters.
Its scalar components can also be unpacked by successive quotient
and remainder operations. All offsets are obtained from lengths,
caps, loop indices and fixed constants. In particular the caller
cannot read a mathematical function of the workspace size.

\step{Dictionary operations}
Use a fixed-depth binary trie on a bounded integer encoding of
each key, with an offset for signed keys. Insertion visits at most
the key width plus a constant number of nodes. Allocate new children
by a counter and store at most one new node per visited level.
In a grouping dictionary keep each record even when the key has
occurred, recording the size and the links needed to walk the
group. Looking up a length visits only the path. Walking the entries
has a separate cost per returned record. Composite keys can be
formed by packing the digits in fixed or computed radices. The
right and left dictionaries of Section~\ref{sec:dictionary} are
rebuilt in reusable space for each pass and displacement.

The original lists have seven dictionaries, one first-index map for
each list, a multiplicity map for each source and a signed-weight map
for each source. Compact lists of distinct representatives and the
array of representative positions for targets are built by actual
scans. Separate full-label tables, flags and inverse lookups serve
the later collision and witness tests. The full joint label space
has size
\[
                  RDY_*\le z^{21\,395\,206}.
\]
We charge its use where a dense label table is convenient.
These bounds also allow radix grouping of the projected types.
In particular the enumeration of coordinate sets, type tuples and
the actual extensions of proposed rows is done by the program.

\step{Composition}
An array-generation loop first computes its length. For each index it
computes the address and the value in scratch words before writing.
The invariant identifies the completed suffix and the cells that
must be preserved. A local call is translated by a computed base.
Direct and indirect work addresses are translated, while original
input addresses stay fixed. In a call using a portion of the caller's
store as its input, the corresponding reads instead address the
protected portion. The formal wrappers save and restore the low
registers they borrow. A typical relocation preserving registers
0 through 8 charges \(32t+327\) for a local cost \(t\).
A run restricted to a span cannot write past that span. This gives
a frame condition above the translated call as well as below it.

More formally the compiler proofs assign to a loop body of work \(L\)
a fixed code, scratch requirement, word degree and clock exponent
\(e\). Its charged cost is bounded by
\begin{equation}\label{eq:charge}
  (L+1)\,\ell_n^e,\qquad
   \ell_n=\lfloor\log(n+2)\rfloor+2.
\end{equation}
Sequential composition feeds the first final store to the second
program, and adds work bounds, increasing \(e\) by a fixed amount.
A loop of computed length \(N\) with a uniform work bound \(L\)
uses \(N(L+1)\) before the same kind of fixed overhead. With varying
bounds we sum the individual bounds plus one per iteration.
This reasoning uses the run of the code for the stated outputs.
The compiler does not have access to \(L\) or to the assertions in
a loop invariant. The proofs of these rules are in
\code{Action}, \code{TourRun}, \code{Fill} and \code{Subcall}.

\subsection{One complete carry}
For a quantity bounded as in~\eqref{eq:charge}, call \(L\) its
work bound. The numerical estimates below have slack for constant
factors and additional powers of \(\ell_n\).
In the two dictionaries, the projected records have bit widths
\(O(\log(n+2))\). Counting their construction, all walks including
misses and the level loop in~\eqref{eq:potential} gives work at most
\(z^{29\,369\,407}\) before fixed polynomial overhead. For detail,
the bound \(z^{29\,369\,400}\) on each of the three classes of
probes in Section~\ref{sec:probe} allows two more powers for addition,
three for path widths, and two for \(\ell+1\). At the single level
where we subtract, a further \(z^{29\,368\,018}\) returns are
affordable. The level is charged even in a failed last test.
Only one pass's dictionaries coexist. Their key counts, requests,
trie nodes and current target array together are bounded by
\(z^{26\,604\,805}\) before the fixed word and addressing overhead.

All the candidate rows and the repeated calls for coordinate
restrictions and types produce only polylogarithmic multipliers.
The same holds for the number of monomials in Section~\ref{sec:moments}.
For each monomial the program recomputes both source weight arrays
from original positions, including the stored deletion bits.
The corrected array has the full high stride. Copy the representative
rows into the next column of the decoder, retaining all completed
columns until the decoding scan. Entries of other rows may be stale.
Every read of a requested value uses its representative. Thus the
column storage is at most \(nR\poly(\ell_n)\) words. This charge
includes every retained column.

For direct restoration, \eqref{eq:coll} and
\(8^{d_{\rm all}}\le z^{18}\) bound the number of removed keys by
\(z^{10\,604\,817}\). A target pays for these keys, \(R\) high labels
and \(DY_*\le z^{10\,790\,403}\) low labels for one chosen cell.
The three scan lengths add. Including a constant number of repetitions
for the four fields gives work at most \(20z^{26\,790\,402}\) for
this part. The final assembly stores four words per target per carry,
requiring at most \(4n z\) result words plus temporary output and
control space.

\step{Peak storage}
Write \(Q=z^{26\,606\,000}\). For sufficiently large \(n\), each
of the bounds just given for stored data, including its fixed
polylogarithmic factors, fits in \(Q\). Table~\ref{tab:areas}
gives the actual placement. Let \(b_*\) be the address immediately
after the original dictionaries and representative map. It is computed
from \(n\), the digit capacities and a fixed scratch length.
The preparation area, including its initial data inside the first
region, has end address at most \(Q\). Let \(\mathcal W_i=b_*+iQ\).
\begin{table}[htbp]
\small\centering
\caption{Simultaneous areas for the large branch.
Intervals are half-open. The result array for each weighted call
is reused after the representative rows have been copied.}\label{tab:areas}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lp{104mm}@{}}
\toprule
Range & Data kept or work performed\\
\midrule
\([0,b_*)\) & Low registers, fixed scratch, source and target dictionaries,
original target map\\
\([\mathcal W_0,\mathcal W_1)\) & Representative lists, shift array, trial rows, labels and
deletion flags, with selection scratch\\
\([\mathcal W_1,\mathcal W_4)\) & Two signed weight arrays and workspace for the last weighted
call, including its temporary output\\
\([\mathcal W_4,\mathcal W_5)\) & Decoder controls and per-cell scratch\\
\([\mathcal W_5,\mathcal W_6)\) & Target representative indices for the decoder\\
\([\mathcal W_6,\mathcal W_7)\) & Committed monomial columns\\
\([\mathcal W_7,\mathcal W_8)\) & Recovered counts and signed sums\\
\([\mathcal W_8,\mathcal W_9)\) & Temporary dictionaries and witness search\\
\([\mathcal W_9,\mathcal W_{10})\) & All carry summaries, final aggregation and copy source\\
\bottomrule
\end{tabular*}
\end{table}

The selection run is limited to \(Q\) words starting at \(b_*\).
Each terminal invocation has a span of \(4Q\) starting there.
It reuses scratch while preserving the required parts of the selection
area. In local coordinates the two weight arrays start at \(Q\)
and \(Q+n_A\). The working base is \(Q+2n+1\).
The code refreshes only three caller fields of the rank header
for mode, source and destination. These are outside the static
fields used to reconstruct the projection. The call preserves
the two enclosing counters and all data from \(\mathcal W_4\) on.
The copy into a column preserves the other columns.
The decoder preserves the required static data and the carry archive.
The final aggregation can overwrite the low area when it writes the
answers at address zero. We obtain \(s_w=\mathcal W_{10}\le11Q\).

\step{Costs on the same execution}
Let \(L_*=z^{29\,369\,650}\).
The selector and one final weighted evaluation each obey
\eqref{eq:charge} with \(L_*\), by the dense and dictionary bounds.
The two source arrays add at most \(2n\) work to one evaluation.
All monomials, the column copies and the decoder together cost
\(L_*+n_A+n_B+2n_C R\) up to a larger fixed exponent in
\eqref{eq:charge}. Indeed a polynomial in \(\ell_n\) absorbs the
number of monomials and the trials of Lemma~\ref{lem:recover}.
Adding selection, materialization of the representative array and
restoration gives at most \(8L_*\) work per carry. The descending
carry loop maintains a correct archive at every larger ordinal.
There are \(2^d\le z\) iterations. The final scan and copy have work
at most \(L_*\), giving a total work bound
\[
    2^d(8L_*+1)+L_* \le 10z^{29\,369\,651}.
\]
The cold start, including the original dictionaries, lists and shift
matrix, costs \(O(n\poly(\ell_n))\). All these statements concern
the same output store. In particular the RAM proof fills the weighted
input, calls the same emitter on the approved labels, copies its
own output, and passes the resulting cells to the witness search.

\subsection{Closing the quantifiers}\label{sec:finish}
First fix \(p,m\), the tables, the power \(k_0\), the code for selection,
and the terminal code. Compile the whole carry loop and final scan.
Only then choose a single scratch length, at least two and at least
the requirements of both the startup and the compiled loop.
Increase the lower size threshold to make this literal at most
\(n+2\), to fit every fixed code offset, and to satisfy the preceding
uniform bounds. The large branch writes the literal into register 17
before building the dictionaries. Thus the scratch and address
premises used in composition hold at the actual initial call.

Scores, coordinate numbers, shifts and addresses are polynomially
bounded integers. For instance the unnormalized row tests use at
most a fixed power of \(n\) times a polynomial in \(d+1\), and the
return score starts below~\eqref{eq:potential}. Matrix evaluations
use the cleared scales of Section~\ref{sec:tensor}. The integer work
space, all inputs and the finite code fit a single sufficiently large
word coefficient \(d_w\). The choice of a larger coefficient preserves
a legal run. The finite instruction tree includes all input-dependent
searches and memory accesses.

By~\eqref{eq:scale}, each fixed \(\ell_n^e\) is \(O_e(z)\) with
the grid fixed. With room to spare, the large branch therefore has
time \(O(z^{29\,370\,900})\) and space \(O(z^{26\,606\,700})\).
For \(n\) below the fixed cutoff the program directly loops over
positions, testing the equation, adding both channels and recording
a success. Its cubic bound on a fixed finite range only changes
the constants. The size test and branch add a fixed 88 time units. The
external charges in~\eqref{eq:total} fit the larger time bound.

To see the exact margins, integer arithmetic gives
\begin{align*}
  18357\rho-10000\cdot29\,370\,900 &= 2\,981\,643,\\
  1663\rho-1000\cdot26\,606\,700 &= 1\,298\,337 .
\end{align*}
Use \(z^\rho\le u^\rho n\) for the large branch.
For one fixed \(C_*>0\) the execution thus satisfies
\begin{equation}\label{eq:finite}
 T^{10000}\le C_*(n+2)^{18357},\qquad
 s_w^{1000}\le C_*(n+2)^{1663}.
\end{equation}
This covers \(n=0\) as well. Taking roots and using \(n+2\le3n\)
for \(n\ge1\) proves the two stated bounds. Together with the
reconstruction in Section~\ref{sec:residuals} this proves Theorem W1,
subject only to the geometric inequality proved next.\hfill\(\square\)

\appendix
\section{The placement inequality}\label{sec:geometry}
We prove the bound used in Lemma~\ref{lem:formula}.
The variance correction follows the chord method of
Liu~\cite[Appendix B]{lm}. We give details of the geometric step,
including a way to handle the equality case of the price on a
flat chart. The last estimate uses six cones and integer polynomials.

\subsection{Normalizing three distances}
For a spectral point, denote the logarithmic price of a shared
binary label on a nonempty finite set \(S\) by \(h(S)\).
We use the price rules from Section~\ref{sec:tensor} and two
further consequences of the spectral geometry
\cite[Lemmas 3.1, 3.2, 3.7 and Theorem 3.15]{zhou}. Prices are monotone in \(S\) and
submodular on two sets with nonempty intersection. For a set of
midpoints of pairs from \(S,T\), its price is at most
\((h(S)+h(T))/2\), by simultaneous geodesic convexity with repetitions.
In particular a singleton has price zero, the price of a pair is its
distance, and the price of the original triple is one.

Write \(\bar s_i=x_j+x_k\) for cyclic \((i,j,k)\) from \((0,1,2)\).
The triangle inequalities give \(x_i\ge0\). The rectangular
diagonal bound is
\begin{equation}\label{eq:distortion}
   D_*=x_0+x_1+x_2-\frac{x_0x_1x_2}{x_0x_1+x_1x_2+x_2x_0}\le1,
\end{equation}
with zero fraction if the denominator vanishes.
This is the inequality \code{Rectangle.diagonal} of~\cite{oai}.
Equivalently, for \(Q_x=\sum_{i<j}x_ix_j>0\) put
\(\pi_i=x_i(x_j+x_k)/(2Q_x)\). Substitution in the spectral
distance inequality
\(4\sum_{i<j}\pi_i\pi_j d(X_i,X_j)\le1\)
gives~\eqref{eq:distortion}. When \(Q_x=0\) use the pair bound.
If \(x_i=0\), take \(Y=X_i\). In~\eqref{eq:price} the two remaining
arms have sum at most one, and each coefficient is at most
\(\max(31012,50616,41630)=50616\).
This also covers coincident sites.

Henceforth all arms are positive. Take \(z_i=x_jx_k\) and define
\[
 Z=\sum_i z_i,\quad \Delta=\prod_i(Z-z_i),\quad
 S_i=Zz_i(Z-z_i),\quad E=2z_0z_1z_2 .
\]
These \(z_i\) are local variables unrelated to the global size grid.
The identity \(\bar s_i\Delta=D_*S_i\) gives upper bounds
\(s_i=S_i/\Delta\ge\bar s_i\). Direct multiplication gives
\(s_i<1\) and
\[
  e=s_0+s_1+s_2-2=E/\Delta>0,\qquad
  t_i=2s_i-e>0 .
\]
Here \(e\le s_i\) since the other two bounds are at most one.
Use
\[
  \tau=(671,1178,1000),\qquad
  \mu_i=\frac{\tau_i t_i}{\sum_j\tau_j t_j},\qquad
  c_i=\mu_i/t_i,\qquad \beta_i=\tfrac12\sum_j c_j-c_i.
\]
All \(\beta_i\) are positive by the strict triangle inequalities
for \(\tau\). Choose \(Y\) minimizing \(\sum_i\mu_i d(Y,X_i)^2\).
Write \(r_i=d(Y,X_i)\) and \(V_0=\sum_i\mu_i r_i^2\).
The CAT(0) squared-distance inequality on geodesics makes a minimizing
sequence Cauchy, so completeness gives \(Y\). Applying the same
inequality on the segment from \(Y\) to any \(Z'\) and taking the
parameter down to zero gives
\[
       V_0+d(Y,Z')^2\le\sum_i\mu_i d(X_i,Z')^2 .
\]
In particular \(r_i\le1\) on setting \(Z'=X_i\).

\subsection{The two tangent constructions}\label{sec:cone}
We recall the specific facts needed about tangent cones. At a
point \(o\), a vector \(\log_o X\) is the germ of the segment
to \(X\) with length \(d(o,X)\). Distances between such vectors
are the limits of distances at a common fraction \(t\) of the
segments divided by \(t\), as \(t\downarrow0\). Allowing positive
rescalings and completing gives the CAT(0) tangent cone. The
logarithm preserves length from the origin and does not increase
distances. We use
\[
       \langle x,y\rangle=
           (\|x\|^2+\|y\|^2-d(x,y)^2)/2 .
\]
This pairing is homogeneous for nonnegative factors in either
argument. Along a segment \([x,y]_s\) in a metric cone one has
\begin{equation}\label{eq:radial}
 \|[x,y]_s\|^2=(1-s)\|x\|^2+s\|y\|^2-s(1-s)d(x,y)^2 .
\end{equation}
Together with the CAT(0) inequality, this implies concavity of
the pairing in either argument along a segment.

The shared-label price rules pass to these cones. For simultaneous
logarithms based at \(o\), their new price is at most the old one.
Indeed, restrict the price system to the radial points at scale
\(t\), multiply prices by \(t^{-1}\), and take a common limit.
The bound by the old price follows by convexity along the radial
segments since the initial placement has price zero. The finite
price rules pass to the limit and extend by continuity to the
completion. For precision, the common limit in \code{GeomAtlas}
is obtained by a single ultrafilter on positive shrinking scales
and the scaled-limit construction for price systems in~\cite{oai}.
The construction applies again at a point of the first cone.

In the cone at \(Y\) put \(v_i=\log_Y X_i\) and
\(d_i=d(v_j,v_k)\le\bar s_i\).
For any \(w\) in this cone,
\begin{equation}\label{eq:mincone}
             V_0+\|w\|^2\le\sum_i\mu_i d(w,v_i)^2.
\end{equation}
To see this, write \(X_i(t)=[Y,X_i]_t\).
The triangle inequality and the weighted square inequality imply
\[
 d(Z',X_i)^2
 \le d(Z',X_i(t))^2/t+(1-t)r_i^2 .
\]
By minimality, \(\sum_i\mu_i d(Z',X_i(t))^2\ge t^2 V_0\).
Let \(Z'\) follow a germ representing \(w\), divide by \(t^2\)
and pass to the tangent limit. Density gives minimality at the
origin for the whole cone. Strong convexity now gives~\eqref{eq:mincone}.

Define
\[
   D_i=-\sum_l\mu_l\langle v_i,v_l\rangle
       =\frac{\mu_j d_k^2+\mu_k d_j^2-V_0-r_i^2}{2},
\]
where the second expression uses cyclic indices. Equation~\eqref{eq:mincone}
gives \(D_i\ge0\), and expansion yields
\begin{equation}\label{eq:deficits}
          V_0=\sum_{\rm cyc}\mu_i\mu_j d_k^2-\sum_i\mu_iD_i .
\end{equation}

\subsection{Why a projected chord has perimeter at most two}
We include the flat-chart argument because the first cone need
not be Euclidean. On a chart parametrized by the closed upper
half-plane, assume the squared distance of two images is a fixed
positive semidefinite quadratic form in their difference.
The induced seminorm is written \(\|\cdot\|_*\).
For any three chart points the price of their images is exactly
their semiperimeter.

Here is a finite-set proof. Write \(K+[0,v]_{\rm end}\) for
\(K\cup(K+v)\). Starting from \(\{0\}\), successively add endpoint
pairs with vectors in the upper half-plane. The price of any
translate and positive scaling of the resulting set, with translation
vector in that half-plane, is at least the scale times the sum of
the vector lengths. To prove the induction, suppose the old lower
bound is \(m\) at unit scale. Let \(B\) be the price of
\(z+t(K\cup(K+v))\), where \(t>0\).
Set \(E_i=(z+itv+tK)/2\).
Each \(E_i\) costs at least \(tm/2\), and \(E_i\cup E_{i+1}\)
costs at most \(B/2\) by the midpoint rule applied to the new
set and the singleton \(itv\). Consecutive unions overlap on
\(E_i\). Submodularity bounds the price of
\(\bigcup_{i=0}^n E_i\) by \(h(E_0)+n(B-tm)/2\).
Its diameter is at least \(nt\|v\|_*/2\). Letting \(n\) grow
proves \(B\ge t(m+\|v\|_*)\).

Order the three chart points \(a,b,c\) by height. Take vectors
\(b-a,c-a,c-b\). Translating their endpoint sum by \(a\) and
scaling by \(1/2\) places every point at a midpoint between
\(\{a,b,c\}\) and \(\{0,c-a,c-b\}\), as is seen by expanding the
eight choices. The preceding lower bound is half the perimeter.
Both triangles have the same side lengths and cost at most their
semiperimeter. The midpoint rule forces equality for both.

Now fix the chord \(\gamma(t)=[v_i,v_j]_t\) and take \(0<t<1\).
In the second cone at \(\gamma(t)\), set
\[
 c=\log v_i/t,\qquad d'=\log v_j/(1-t),\qquad u=\log v_k .
\]
The two axis vectors have common length \(d_k\) and are opposite.
For every \(u\),
\(\langle c,u\rangle+\langle d',u\rangle\le0\)
by pairing concavity at their midpoint. For \(u=\log_{\gamma(t)}v_k\), equality holds on a dense set
of \(t\). In fact put \(L(t)=\langle c,u\rangle\) and
\(R(t)=-\langle d',u\rangle\). If \(t<t'\), comparison of radial
pairings at the two endpoints of the subsegment gives
\[
 R(t)\le
 \frac{d(\gamma(t'),v_k)^2-d(\gamma(t),v_k)^2}{2(t'-t)}
       \le L(t').
\]
For the left inequality use distance contraction under the
logarithm at \(\gamma(t)\) and expand the squared distance from
\((t'-t)d'\) to \(u\). The right inequality follows at the other
endpoint. Thus the open gaps \((L(t),R(t))\) are disjoint and only
countably many can be nonempty.

At equality, the three vectors \(tc,(1-t)d',u\) lie in a chart
of the preceding kind. To verify this, write \(x\oplus y\) for
twice the midpoint of \(x,y\) and send \((a,b)\), \(b\ge0\), to
\((bu)\oplus(ac)\) for \(a\ge0\) and to
\((bu)\oplus((-a)d')\) otherwise. The quadratic form is
\[
        a^2d_k^2+2ab\langle c,u\rangle+b^2\|u\|^2 .
\]
Indeed~\eqref{eq:radial} gives the squared norm of a sum and
concavity gives \(\langle w,x\oplus y\rangle\ge
\langle w,x\rangle+\langle w,y\rangle\), with equality for
\(w=x,y\). Translating a vector satisfying the axis equality by
\(ac\), \(a\ge0\), preserves that equality, by applying this
inequality to the two opposite directions. Translation by \(ad'\)
then recovers the vector, since its norm is restored and its
pairing with the starting vector is at least that squared norm.
Applying the pairing inequality also to this inverse gives equality
for any testing vector satisfying the axis equality. Expanding the
pairing of two chart images now gives the stated distance formula.

Let \(p',q'\) be the distances from \(u\) to the two endpoint
logarithms. The price of the triple is at most one after both
logarithms. The chart argument and the axis equality give
\begin{align}
 0\le p'\le d_j,\quad 0\le q'\le d_i,\quad &p'+q'+d_k\le2,\label{eq:chord1}\\
 (1-t)(p')^2+t(q')^2
    &=d(\gamma(t),v_k)^2+t(1-t)d_k^2 . \label{eq:chord2}
\end{align}
By compactness we can take a limit along regular \(t\)'s, so
for every interior \(t\) there exist \(p',q'\) satisfying both
relations. This argument includes the degenerate chord.

\subsection{Variance and an integer certificate}
In~\eqref{eq:chord2} set \(t=t_j/(t_i+t_j)\).
Using~\eqref{eq:mincone} with \(w=\gamma(t)\) and
\eqref{eq:radial} gives
\begin{equation}\label{eq:chord3}
 t_i(p')^2+t_j(q')^2\ge
 t_i\big(d_j^2-2D_i/\mu_k\big)+t_j\big(d_i^2-2D_j/\mu_k\big).
\end{equation}
Indeed, in the right side of~\eqref{eq:mincone} the first two
squared distances are \(t^2d_k^2\) and \((1-t)^2d_k^2\).
Substitution of the displayed formula for \(D_i,D_j\) then gives
\eqref{eq:chord3}, the chord estimate of~\cite[Appendix B]{lm}.

Set \(F_i=s_i^2-d_i^2\). For \(0\le a\le s\) one has
\((2s-e)\min(s-a,e)\le s^2-a^2\). Apply this first to
\((s_j,p'),(s_i,q')\) and then to \((s_k,d_k)\).
By~\eqref{eq:chord1} the three deficits in length sum to at least
\(e\), and so do the three truncated deficits. Hence
\[
 t_i(s_j^2-(p')^2)+t_j(s_i^2-(q')^2)
                  \ge t_it_j(e-F_k/t_k).
\]
Combining with~\eqref{eq:chord3} gives
\[
       \Lambda_k=t_iD_i+t_jD_j-
       \tfrac12\mu_k t_i t_j\Big(e-\sum_l F_l/t_l\Big)\ge0 .
\]
In particular the slack from enlarging the original distances
is retained. With
\[
 \Psi=\frac{t_0t_1t_2}4\Big(\big(\sum_i c_i\big)^2-2\sum_i c_i^2\Big),
 \qquad
 \mathcal V=\sum_{\rm cyc}\mu_i\mu_j s_k^2-e\Psi ,
\]
expansion using \(\beta_i+\beta_j=c_k\) and~\eqref{eq:deficits}
gives
\[
     \mathcal V-V_0=
       \sum_{\rm cyc}\big(t_it_j\beta_k^2 F_k+\beta_k\Lambda_k\big)
       \ \ge\ 0 .
\]
Weighted Cauchy--Schwarz now gives
\((w\cdot r)^2\le\mathcal V\sum_i w_i^2/\mu_i\).

We specify the finite check of the remaining numerical inequality.
Use the integer vectors \(b,w\) of~\eqref{eq:price} and
\(\tau\) above. Define
\begin{align*}
 T_i&=2S_i-E,& D_\tau&=\sum_i\tau_iT_i,& H_0&=T_0T_1T_2,\\
 K_0&=\big(\sum_i\tau_i\big)^2-2\sum_i\tau_i^2,&
 J_0&=50948\Delta-b\cdot S,& \Pi&=\tau_0\tau_1\tau_2 .
\end{align*}
Put
\[
 A_0=\sum_{\rm cyc}w_i^2\tau_j\tau_kT_jT_k,\qquad
 B_0=4\sum_{\rm cyc}\tau_j\tau_k T_jT_k S_i^2-EH_0 K_0 .
\]
We have \(T_i>0\), \(\mathcal V=B_0/(4D_\tau^2\Delta^2)\)
and \(\sum_i w_i^2/\mu_i=D_\tau A_0/(\Pi H_0)\).
The coefficients of \(J_0\) are nonnegative. It suffices to check
the homogeneous polynomial of degree 18
\begin{equation}\label{eq:cone}
                  4\Pi D_\tau H_0 J_0^2-A_0 B_0\ge0 .
\end{equation}

Let \(e_i\) be the coordinate vectors and take
\(R=(9,1,6),\,U=(3,1,2),\,V=(1,0,1),\,W=(6,1,4)\).
The six cones generated by these triples of columns cover the
nonnegative orthant.
\[
 \begin{array}{lll}
 [e_0,U,R], &[V,e_2,R], &[W,e_2,R],\\
 {}[e_0,e_1,U], &[e_0,V,R], &[e_1,e_2,W].
 \end{array}
\]
Indeed subtract \(\min_i(z_i/R_i)R\) from \(z\), reaching a coordinate
face. Subdivide the resulting three cones using
\(3U=2e_1+R,\ V=e_0+e_2,\ 3W=e_1+2R\), respectively.
In each case the ratio of the two corresponding coefficients
determines the subcone.

For each matrix \(L\) above substitute \(z=L(a,b',c)^{\mathsf T}\)
into the left side of~\eqref{eq:cone}. Ordinary expansion gives
only nonnegative coefficients. A short reproduction rule is to store
an integer polynomial by its triples of exponents, multiply by adding
triples and multiplying coefficients, and add terms with the same
triple before testing the sign. Start with the three linear forms
from \(L\), form \(Z,\Delta,S_i,E,T_i\) in order, then the displayed
expressions for \(D_\tau,H_0,J_0,A_0,B_0\). There are only
\(\binom{20}{2}=190\) coefficient positions of degree 18 per cone.
The six files \code{Cone0.lean} through \code{Cone5.lean} instead
expand the defining expressions by ring normalization and prove
nonnegativity in the kernel. The coverage proof is in \code{Cones.lean}.

It follows that \(w\cdot r\le J_0/\Delta=50948-b\cdot s\).
Since \(\bar s_i\le s_i\), this proves the desired placement
inequality~\eqref{eq:price} and completes the proof.

\clearpage
\section*{Proof files and scope of verification}
\markright{Proof files and references}
\addcontentsline{toc}{section}{Proof files and scope of verification}
The formal statement for Theorem W1 is
\code{Word3.word_ram_theorem} in \code{Word3/Theorem.lean}.
The companion package is identified by
\href{https://github.com/LamKappa/research-results/tree/3sum/word-ram/v1/results/3sum/word-ram/formal}{\code{3sum/word-ram/v1}}.
The proof uses Lean 4.35.0, a locked Mathlib revision and a
source manifest for the OpenAI library~\cite{oai}.
The map below gives entry files relative to the \code{Word3} directory.
The verification record lists the precise inputs, checks and remaining
limits. The paper and the Lean development express the proof at
different levels of detail. The formal statement is about a finite
program in the specified machine model. It supplies neither an extracted
high-performance implementation nor empirical performance estimates.

\begin{center}\small
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Question & Where to start in the proof\\
\midrule
What is a word, step or answer? & \code{Machine}, \code{Contract}, \code{OriginalRows}\\
Which pairs survive? & \code{Carry}, \code{Rank}, \code{Collision}, \code{Zero}\\
How are test rows chosen? & \code{RankMenu}, \code{RankSelectionRun}\\
What is merged and removed? & \code{OrbitBlock}, \code{Wiring}, \code{ProbeCell}\\
Why is the fixed formula small? & \code{Place}, \code{Cones}, \code{PlacementTheorem}\\
Where do charges meet outputs? & \code{MainProduce}, \code{MainOne}, \code{MainBoot}\\
How do the powers follow? & \code{MainLarge}, \code{AllTargets}, \code{ReadJoint}\\
\bottomrule
\end{tabular*}
\end{center}

\step{Following a result backwards}
A reader can check the output specification before looking at
the construction. In \code{OriginalRows}, \code{matchesAt} filters
a finite product of position sets. In \code{Contract}, \code{Answers}
uses the corresponding list. The proof of \code{Answers.rows}
identifies both sums and the status of each witness. In
\code{ReadJoint}, the store, space and time variables are taken
from the same proof of \code{Completion}. The direct finite inequalities
are exposed by \code{Word3.all_targets_joint}.
The first four output words occupy the beginning of the work area
when the target list is nonempty.

\step{Where the abstract operations are discharged}
The row-selection proof calls an evaluator at intermediate plans.
The implementation in \code{RankSelectionRun} supplies it through
the two preliminary tests and the actual indicator sums.
\code{MainAgreement} identifies the resulting plan with the one
used by the decoder. \code{MainPlan} connects it to the terminal
emitter. \code{MainProduce} then obtains the decoded columns from
the emitted values, and \code{MainTour} passes a completed archive
to the final scan. These intermediate conditions are internal proof
obligations. The statement for W1 quantifies over only the two
magnitude parameters, the program and constants, the input and the
execution witnesses.

\step{Trust boundary}
The packaged source includes a list of declarations to inspect for
transitive axioms. The imported libraries and adapted files are
identified in the build guide. Computational checks of the fixed
inequalities alone would leave the execution, output and memory
claims open. The main proof connects those estimates to the
instruction rules, including the small-size branch. See the
companion verification record for the scope of independent replay.

\par\begingroup\interlinepenalty=10000
\step{Disclosure}
This is an AI research candidate. OpenAI models working through
Codex developed the arguments, prepared the Lean files, wrote the
manuscript and performed review tasks. Separate AI readers can
share blind spots. No human proof review is claimed. LamKappa serves
as release maintainer only. No priority or institutional endorsement
is claimed.\par\endgroup

\step{Reuse}
The original text, figures and \LaTeX{} are available under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}
to the extent applicable rights are held. Original proof code and
configuration use Apache-2.0. The companion notices identify the
adapted and external material.

\clearpage
\begingroup
\small
\renewcommand{\refname}{References}
\phantomsection

\endgroup

\end{document}